\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,booktabs}
\usepackage[margin=26mm,top=25mm,bottom=26mm,headheight=14pt,headsep=9pt]{geometry}
\usepackage{xcolor}
\usepackage{tikz}
\definecolor{ink}{RGB}{22,57,85}
\definecolor{sky}{RGB}{120,170,215}
\definecolor{sand}{RGB}{226,160,96}
\tikzset{every picture/.style={line cap=round}}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink,
  pdftitle={The number of cancellable petal permutations},
  pdfauthor={Mohan Kolli}]{hyperref}
\usepackage{orcidlink}
\newtheorem{theorem}{Theorem}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{conjecture}[theorem]{Conjecture}
\newcommand{\E}{\mathbb E}
\newcommand{\Pro}{\mathbb P}
\newcommand{\T}{\mathcal T}
\newcommand{\Ai}{\operatorname{Ai}}
\newcommand{\eps}{\varepsilon}
\newcommand{\sect}[1]{\section[#1]{\color{ink}#1}}
\DeclareUnicodeCharacter{2115}{\ensuremath{\mathbb N}}
\DeclareUnicodeCharacter{211D}{\ensuremath{\mathbb R}}
\DeclareUnicodeCharacter{211A}{\ensuremath{\mathbb Q}}
\DeclareUnicodeCharacter{2124}{\ensuremath{\mathbb Z}}
\DeclareUnicodeCharacter{207B}{\ensuremath{{}^{-}}}
\DeclareUnicodeCharacter{1D4DD}{\ensuremath{\mathcal N}}
\DeclareUnicodeCharacter{2227}{\ensuremath{\wedge}}
\DeclareUnicodeCharacter{2200}{\ensuremath{\forall}}
\DeclareUnicodeCharacter{2203}{\ensuremath{\exists}}
\DeclareUnicodeCharacter{2264}{\ensuremath{\le}}
\DeclareUnicodeCharacter{2192}{\ensuremath{\to}}
\DeclareUnicodeCharacter{2211}{\ensuremath{\textstyle\sum}}
\DeclareUnicodeCharacter{2208}{\ensuremath{\in}}
\begin{document}
\thispagestyle{plain}
\begin{center}
{\Large\bfseries\color{ink} The number of cancellable petal permutations\par}
\vspace{11pt}
{\large Mohan Kolli\,\orcidlink{0009-0008-0270-2045}}\\[3pt]
{\small\href{mailto:mohan@atemporalmath.org}{\texttt{mohan@atemporalmath.org}}}\\[3pt]
{\small 26 December 2026}
\end{center}
\setlength{\abovedisplayshortskip}{6pt plus 2pt}

\begin{abstract}
A petal diagram of a knot is described by a permutation of odd size $N=2n+1$, the list of heights at which the curve passes through a single multiple crossing. Call the permutation cancellable if it can be reduced to one entry by repeatedly deleting two cyclically neighboring entries with cyclically neighboring heights. The knot is then trivial. Even-Zohar, Hass, Linial and Nowik asked for the number $F_N$ of cancellable permutations and placed it between $8^nn!$ and $32^nn!$ up to polynomial factors. We prove that $F_{2n+1}=27^nn!\exp\bigl(3(3/16)^{1/3}a_1n^{1/3}+O(\log n)\bigr)$, where $a_1=-2.338\ldots$ is the largest zero of the Airy function. We also give an exact recurrence for $F_N$ and explicit lower and upper bounds for every $n$. The proof writes $F_N$, up to a polynomial factor, as $27^nn!$ times the expected weight of a random walk with steps $-1$ and $+2$, and applies the method of upper and lower solutions of Elvey Price, Fang and Wallner. For this expected weight we obtain an asymptotic formula with the power $n^{-7/12}$. Consequently a uniformly random petal diagram with $N$ petals is an unknot with probability at least $F_N/N!=n^{-n}(27e/4)^{n}\exp\bigl(3(3/16)^{1/3}a_1n^{1/3}+O(\log n)\bigr)$. The recurrence, the explicit bounds and, as a limit, the constant in front of $n^{1/3}$ are verified in Lean. The error term $O(\log n)$ and the asymptotic formula are proved on paper only.
\end{abstract}

\sect{Introduction}\label{sec:intro}

\paragraph{Petal diagrams and petal permutations.}
A petal diagram of a knot is a projection with a single multiple crossing. The curve visits the crossing $N=2n+1$ times, an odd number. Two consecutive visits are joined by a petal, and no petal encloses another one. The knot is determined by the heights of the $N$ visits. Listing the ranks of these heights in the order of traversal gives a permutation of $N$ entries, the \emph{petal permutation}. Figure~\ref{fig:petal} shows an example with $N=5$. In the \emph{petal model} of a random knot the permutation is uniformly distributed over all $N!$ possibilities \cite{ehln,petal}.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[line width=0.9pt]
\draw[ink] plot[domain=0:180,samples=361,smooth cycle] ({2.1*cos(5*\x)*cos(\x)},{2.1*cos(5*\x)*sin(\x)});
\draw[sand,line width=1.8pt] plot[domain=54:90,samples=121,smooth] ({2.1*cos(5*\x)*cos(\x)},{2.1*cos(5*\x)*sin(\x)});
\fill[ink] (0,0) circle (2.2pt);
\foreach \h/\a in {1/192,3/48,2/264,5/120,4/336} {\node[font=\small,inner sep=1pt] at (\a:1.5) {$\h$};}
\draw[ink,->,>=stealth] (213:2.32) arc (213:225:2.32);
\end{tikzpicture}
\caption{A petal diagram with permutation $1\,3\,2\,5\,4$. The curve passes five times through the marked multiple crossing. The number beside a strand that leaves the crossing is the height of this visit. The traversal starts with the strand of height $1$ in the direction of the arrow. The thick petal joins the consecutive visits of heights $3$ and $2$. Pulling it free leaves the three visits of heights $1$, $5$, $4$.}
\label{fig:petal}
\end{figure}

\paragraph{Cancellable permutations.}
Suppose that two consecutive visits to the multiple crossing are also neighbors in height. Then the petal between them can be pulled free, and the knot has a petal diagram with two petals fewer. On the permutation this deletes two entries which are neighbors in position and in height. The precise definition is as follows. Let $N=2n+1$ be odd and write a permutation of $N$ entries as the list of heights in the order of positions. We also call a permutation, written as a list, a \emph{word}.
At the current size $m\ge3$, a deletion removes two entries at consecutive positions modulo $m$ whose heights differ by $\pm1$ modulo $m$, then reranks the surviving positions and heights. At size three every pair qualifies. A pair of entries that may be deleted from the current word is called \emph{available}. A permutation is \emph{cancellable} if it is reducible to one entry by deletions, and $F_N$ denotes the number of cancellable permutations of $N$ entries. Rotations of a permutation are counted separately.
For example $1\,3\,2\,5\,4$ reduces to $1\,5\,4$ by deleting the entries $3$ and $2$. After reranking this is $1\,3\,2$, which reduces to one entry. In $1\,3\,5\,2\,4$ any two neighboring entries have heights differing by $\pm2$ modulo $5$, so no deletion is possible.
A cancellable permutation represents the unknot, see Lemma~\ref{unknotlemma}. The converse fails, see Section~\ref{sec:statements}.

\paragraph{The question.}
Even-Zohar, in joint work with Hass, Linial and Nowik, asked how many permutations of $2n+1$ entries are cancellable \cite[pp.~77--78, Question~7]{pp2018}, \cite[slide~34]{slides}.
The slides place the number between $8^nn!$ and $32^nn!$, up to polynomial factors.
We take adjacency to be cyclic in both orders. Linear adjacency in either order changes the exact values but not the growth rate, as shown in Section~\ref{sec:rate}.

\paragraph{Results.}
Our main result is part (iii) of Theorem~\ref{airythm}. It says that
\[
 F_{2n+1}=27^nn!\,\exp\Bigl(3\Bigl(\frac3{16}\Bigr)^{1/3}a_1n^{1/3}+O(\log n)\Bigr),
\]
where $a_1=-2.338\ldots$ is the largest zero of the Airy function. We first state an exact recurrence for $F_N$ and the exponential growth rate. Here $[x^N]$ denotes the coefficient of $x^N$ in a power series.

\begin{theorem}[Exact recurrence]\label{recurrence}
For odd $N\ge3$, put $\Phi=x(1+x^2)/(1-x^2)$ and $\Psi=2x^2/(1-x^2)$. Then
\begin{equation}\label{cycliccount}
 2N=\sum_{t=1}^N(-1)^{N-t}\frac{N^2}{t^2}
 \sum_{\substack{1\le s\le t\\ s\text{ odd}}}
 \binom ts \frac{t!}{s!}F_s [x^N]\Phi^s \Psi^{t-s}.
\end{equation}
The $t=N$ term is $F_N$, so $F_1=1$ starts the recurrence. For $N=3,5,7,9,11,13$ it gives $6$, $110$, $3\,934$, $223\,470$, $17\,896\,406$, $1\,871\,944\,750$, respectively.
\end{theorem}

The next theorem gives the exponential growth rate. The base $27$ lies within the earlier range from $8$ to $32$.

\begin{theorem}[Growth rate]\label{rate}
We have
\[
 \lim_{n\to\infty}(F_{2n+1}/n!)^{1/n}=27.
\]
For every $n\ge0$, with $N=2n+1$, we have
\[
 F_N\le N\,4^n n!\binom{3n}n\le N\,27^n n!.
\]
\end{theorem}

The third theorem gives the size of $F_N$ up to a polynomial factor. It uses two auxiliary counts. Let $L_n$ count the words of $2n$ entries that are reducible to the empty word using linear adjacency in both orders. There a pair is available if its entries are at consecutive positions and have consecutive heights, not taken cyclically. A successful reduction of such a word matches the entries that are deleted together. We call this matching, without the order of the deletions, a \emph{successful matching}. A \emph{matched word} is a word together with a successful matching of it. Let $A_n(1)$ count the matched words with $2n$ entries, and put $U_n=2^{-n}A_n(1)$. The notation $A_n(1)$ comes from a refined count in Section~\ref{sec:statements}. The numbers $U_n$ satisfy the simple recurrence \eqref{urec}. Let $0>a_1>a_2>\cdots$ be the zeros of the Airy function $\Ai$, and put
\[
 K=3\Bigl(\frac3{16}\Bigr)^{1/3}=9\cdot12^{-2/3}=1.71707\ldots,\quad a_1=-2.33810741\ldots,\quad Ka_1=-4.014697\ldots .
\]

\begin{theorem}[The constant in the exponent]\label{airythm}
Put $\beta=8\log2/\log1.64=11.209\ldots$.
\begin{enumerate}
\item[(i)] There is a constant $\kappa_A>0$ such that, as $n\to\infty$,
\[
 A_n(1)=2^nU_n\sim\kappa_A\,27^nn!\,e^{Ka_1n^{1/3}}\,n^{-7/12} .
\]
\item[(ii)] For every $n\ge1$, with $N=2n+1$, the three counts agree up to a polynomial factor:
\[
 (2n+1)^{-\beta}A_n(1)\le L_n\le A_n(1),\qquad
 N^{1-\beta}A_n(1)\le F_N\le N^2A_n(1) .
\]
\item[(iii)] Consequently, as $n\to\infty$,
\[
 F_{2n+1}=27^nn!\,\exp\bigl(Ka_1n^{1/3}+O(\log n)\bigr),
\]
and the same holds for $L_n$.
\end{enumerate}
\end{theorem}

The constants in the proof of (i) are not made explicit, and those that the proof gives are very large. Numerically $\kappa_A\approx3.1209$, but this value is not proved. The error term $O(\log n)$ in (iii) comes from the comparison (ii). The next theorem has explicit constants and holds for every size. Its constants in the exponent are not sharp.

\begin{theorem}[Explicit bounds for every size]\label{stretched}
For every $n\ge1$ we have
\[
 27^nn!\,e^{-20n^{1/3}}\le A_n(1)\le3e^6\,27^nn!\,e^{-2n^{1/3}} ,
\]
and hence, with $N=2n+1$,
\[
 N^{-11}\,27^nn!\,e^{-20n^{1/3}}\le F_N\le3e^6N^2\,27^nn!\,e^{-2n^{1/3}} .
\]
\end{theorem}

For the petal model these results on $F_N$ give the following.

\begin{corollary}[Probability of the unknot]\label{unknot}
Let $N=2n+1$ and let $\mathcal K$ be the knot of a uniform random permutation in the $N$-petal model. Then, as $n\to\infty$,
\[
 \Pro\{\mathcal K\text{ is the unknot}\}\ge \frac{F_N}{N!}
             =n^{-n}\Bigl(\frac{27e}4\Bigr)^{n}\exp\bigl(Ka_1n^{1/3}+O(\log n)\bigr) .
\]
For every $n\ge1$ we also have $\Pro\{\mathcal K\text{ is the unknot}\}\ge N^{-11}\,27^nn!\,e^{-20n^{1/3}}/N!$.
\end{corollary}

For $F_N$ itself we have no asymptotic formula. The following statement is not proved.

\begin{conjecture}\label{airyconj}
There are constants $\kappa_F>0$ and $\gamma_F$ with
\[
 F_{2n+1}\sim\kappa_F\,27^nn!\,e^{Ka_1n^{1/3}}\,n^{\gamma_F} .
\]
\end{conjecture}

By Theorem~\ref{airythm} any such $\gamma_F$ lies between $-\frac7{12}+1-\beta$ and $-\frac7{12}+2$. The fits of Section~\ref{sec:constant} suggest $\gamma_F\approx0.85$ and $\kappa_F\approx0.7$.

\paragraph{Comparison with what was known.}
For each fixed knot a petal probability of at least order $n^{-n}$ was known \cite[Section~3.5]{survey}. For the unknot the elementary bound is $1/(2n+1)!!=2^n n!/(2n+1)!$ \cite[slide~27]{slides}. The lower end of the range on \cite[slide~34]{slides} replaces the base $2$ by $8$, up to polynomial factors. We show that the contribution from cancellations has the base $27$.
In the other direction, Even-Zohar, Hass, Linial and Nowik proved that the probability of each fixed knot tends to zero \cite[Theorem~5]{petal}. They conjecture at least exponential decay in $n$ for this probability \cite[Discussion and Questions, item~2]{petal}, and Even-Zohar \cite[Section~5.4]{survey} conjectures the stronger decay $e^{-\omega(n)}$. In a different model, where the knot is read off the cycle diagram of a permutation, Cornwell and McNew \cite[Theorem~1.1]{cm} showed that the cyclic permutations giving the unknot are counted by the large Schr\"oder numbers. We found no earlier answer to the question about cancellable permutations beyond the range on the slides. The sequences $F_N$, $L_n$, $A_n(1)$ and $U_n$ of this paper were not found in the data files of the On-Line Encyclopedia of Integer Sequences as of 24 December 2026.

Factors of the form $e^{ca_1n^{1/3}}$ with the Airy zero $a_1$ are known for other combinatorial classes. Elvey Price, Fang and Wallner \cite{epfw} established such a factor for compacted binary trees, by explicit upper and lower solutions of a recurrence. We use their method. Ghosh Dastidar and Wallner \cite{gdw} extended it to relaxed $k$-ary trees. For $k=3$ their walk has, up to reversal, the same steps as ours and a penalty four times as strong. A general estimate of Mallein \cite{mallein} for random walks with a time-dependent area penalty predicts the constant $Ka_1$, with an error $o(n^{1/3})$ in the exponent.

What is specific to this paper is the counting problem, the exact recurrence \eqref{cycliccount}, the exact stage sum \eqref{stagesum} and the reduction to a weighted walk in three parameters. The error in the exponent of $F_N$ is $O(\log n)$, in place of the $o(n^{1/3})$ of the general estimate. For the matched words we prove an asymptotic formula, while the comparison arguments in \cite{epfw,gdw} give the order of magnitude. For tree-child networks asymptotic expansions are known, by other methods \cite{macstu,pons}. Section~\ref{sec:constant} gives the details.

\paragraph{Scope.}
The count concerns cancellable permutations and not all permutations that represent the unknot. There are unknotted petal diagrams with nine petals that are not cancellable, see \cite{vern} and Section~\ref{sec:statements}. Nothing in this paper bounds the number of all unknotted permutations from above, and the decay rate of the probability of the unknot in the petal model remains open. The proofs of the theorems use no computer calculation. Conjecture~\ref{airyconj} is supported by numerical fits only. Section~\ref{sec:lean} says which statements are proved in Lean and which are proved on paper only. The proofs were developed with AI systems, as described in Section~\ref{sec:origin}. No specialist has read the paper.

\paragraph{Organization.}
Section~\ref{sec:statements} explains the layers of a matched word and contains first values and a comparison of the bounds. Sections~\ref{sec:recurrence} and~\ref{sec:rate} prove Theorems~\ref{recurrence} and~\ref{rate}. Section~\ref{sec:words} compares words with matched words and proves part (ii) of Theorem~\ref{airythm}. Section~\ref{sec:walk} writes $A_n(1)$ in terms of a weighted random walk and proves Theorem~\ref{stretched}. Sections~\ref{sec:theta} and~\ref{sec:equiv} prove the rest of Theorem~\ref{airythm}. Section~\ref{sec:constant} discusses the constant, the numerical evidence and the literature, and Section~\ref{sec:tables} contains numerical tables and finite checks. Section~\ref{sec:lean} states what is verified in Lean, and Section~\ref{sec:origin} describes the origin of the paper and the use of AI. Appendix~\ref{app:lean} quotes the Lean statements and says how to check them. Letters that are introduced inside a proof are used only there, unless a later proof refers back to them.

\sect{Matched words and first values}\label{sec:statements}

\paragraph{Layers and gaps.}
Consider a matched word, with linear adjacency in both orders. A matched pair is \emph{exposed} if its two entries are adjacent in both current orders. Thus every exposed pair is available, but an available pair need not be matched. Removing all exposed matched pairs at once is one \emph{round} of peeling. The pairs removed in one round form a \emph{layer}, and what remains is the \emph{residual} matched word. Without its matching we call it the residual word. Let $A_{n,d}$ count the matched words with $2n$ entries of which exactly $d$ matched pairs are exposed, with $A_{0,0}=1$. Then
\[
 A_n(1)=\sum_dA_{n,d}
\]
is the value at $z=1$ of the polynomial $\sum_dA_{n,d}z^d$.

A word with $2r$ entries has $2r+1$ \emph{gaps} in each order, counting the two ends. The \emph{interior gap} of an exposed pair in one order is the gap between its two entries in that order. A \emph{block} is a pair of new entries that are inserted next to each other into one gap. When blocks are inserted, the \emph{occupancy} of a gap is the number of blocks inserted into it. The \emph{orientation} of a pair says whether its left entry is its lower or its higher entry.

\paragraph{First values.}
Table~\ref{tab:first} lists the first values of the counts, together with the lower bound $F_N/N!$ of Corollary~\ref{unknot} for the probability of the unknot, rounded to four digits.
\begin{table}[htbp]
\centering
\small
\begin{tabular}{rrrrrrrr}
\toprule
$n$ & $N$ & $L_n$ & $A_n(1)$ & $U_n$ & $F_N$ & $N\,4^nn!\binom{3n}n$ & $F_N/N!$\\
\midrule
$1$ & $3$ & $2$ & $2$ & $1$ & $6$ & $36$ & $1.0000$\\
$2$ & $5$ & $22$ & $28$ & $7$ & $110$ & $2\,400$ & $0.9167$\\
$3$ & $7$ & $546$ & $872$ & $109$ & $3\,934$ & $225\,792$ & $0.7806$\\
$4$ & $9$ & $22\,878$ & $44\,272$ & $2\,767$ & $223\,470$ & $27\,371\,520$ & $0.6158$\\
$5$ & $11$ & $1\,399\,618$ & $3\,180\,320$ & $99\,385$ & $17\,896\,406$ & $4\,059\,095\,040$ & $0.4483$\\
$6$ & $13$ & $114\,690\,822$ & $298\,422\,976$ & $4\,662\,859$ & $1\,871\,944\,750$ & $711\,717\,027\,840$ & $0.3006$\\
\bottomrule
\end{tabular}
\caption{First values. The numbers $F_N$ come from \eqref{cycliccount} and $A_n(1)=2^nU_n$ from \eqref{urec}. The numbers $L_n$ come from exhaustive search.}
\label{tab:first}
\end{table}

\paragraph{Comparison of the bounds.}
The bound $F_N\le N\,4^nn!\binom{3n}n$ of Theorem~\ref{rate} is of order $n^{1/2}27^nn!$. The closed upper bound for $F_N$ in Theorem~\ref{stretched} is smaller than this one exactly when $n\ge795$, and then by a factor growing like $\exp(2n^{1/3})/n^{3/2}$. Indeed the quotient of the second bound by the first decreases for $n\ge14$, since its logarithm changes from $n$ to $n+1$ by at most $\frac3{2n}-\frac23(n+1)^{-2/3}<0$. For $n\le795$ the values were computed. For every $n$ the bound $F_N\le N^2A_n(1)$ with the exact value from \eqref{urec} is at least as strong as both, see Table~\ref{tab:logs}.

\paragraph{Unknots that are not cancellable.}
The rate in Theorem~\ref{rate} concerns cancellations alone. Up to rotation of positions, Vernitski \cite[Result~B and Table~2]{vern} reports $562$ seven-petal and $24\,992$ nine-petal words that represent the unknot. The recurrence gives $F_7/7=562$ and $F_9/9=24\,830$. Thus all seven-petal unknots are cancellable, whereas $162$ nine-petal words that represent the unknot are not. None of these $162$ words has an available pair, since a deletion would leave a seven-petal unknot, which is cancellable. Vernitski also allows crossing exchanges and two symmetries. With these moves every unknot with at most seven petals can be reduced without raising the number of petals, but $108$ of the nine-petal words cannot \cite[Results~A and~B]{vern}. Adams et al.\ \cite[Section~5]{adams} give an eleven-petal unknot with no available pair. So an upper bound for $F_N$ gives no upper bound for the probability of the unknot. A dataset of McCurdy, Parsley, Rawdon, Tran and Whalen \cite{mprtw} records the knot types with at most $16$ crossings of the petal permutations with $5$, $7$, $9$, $11$ and $13$ petals. We have not used it. Sun and Chen \cite{sunchen} study petal words that cannot be shortened without first adding petals, and show that the proportion of petal words with no available pair tends to $e^{-2}$.

\sect{The unknot and the exact recurrence}\label{sec:recurrence}

\begin{lemma}\label{unknotlemma}
A cancellable permutation represents the unknot.
\end{lemma}

\begin{proof}
A cyclic shift of positions changes the starting strand. A cyclic shift of heights takes the top strand around the outside of the diagram to the bottom \cite[Proposition~3]{pp2018}, \cite[slide~21]{slides}. After such a shift the two consecutive visits in a deletion are consecutive in ordinary height. Their connecting petal encloses no other petal and the slab between their levels at the multiple crossing contains no other strand. Pulling this petal free and straightening the arc removes the two visits \cite[Section~5]{adams}, \cite[Section~2.1]{colton}. Thus every cancellable word gives the unknot.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{recurrence}]
We first show the \emph{first-choice property}: if a word is reducible, it stays reducible after any available deletion.
Disjoint available deletions commute. If two overlap, the three entries are consecutive in each order and either deletion leaves the same two cyclic orders up to relabeling. At size three both leave one entry. The first-choice property now follows by induction on the size.

The rest of the proof is an inclusion-exclusion over marked adjacencies. This is a standard tool for Hertzsprung's problem, which asks for the number of permutations without neighboring entries of neighboring height, see \cite[Section~2]{claesson}. Specific to our case is that the odd runs below decide whether a word is reducible, so that the numbers $F_s$ appear.

Call two consecutive positions of a word, taken modulo $N$, a position edge. Now sum $(-1)^{|\mathcal M|}$ over all pairs of a reducible word and a set $\mathcal M$ of its available position edges. We call the edges in $\mathcal M$ marked. For each word the sum over $\mathcal M$ is zero, since at least one edge is available, so the total is zero. We split it according to whether $\mathcal M$ consists of all $N$ position edges. If it does, consecutive heights differ by $\pm1$ modulo $N$ throughout, and the sign cannot change without repeating a height. There are therefore $2N$ such words, for $N=3$ all six. They are reducible and contribute $-2N$ in total, because $N$ is odd.

Otherwise the marked paths, including isolated vertices, form $t=N-|\mathcal M|$ \emph{runs}. Each is a cyclic interval in both orders by the same sign argument. A run of length at least two is increasing or decreasing modulo $N$, so it has two orientations. This also holds for $t=1$, where the word is a single run that is cut at its only unmarked edge. Deleting disjoint consecutive pairs within each run is legal. Even runs disappear and each odd run leaves a singleton. By the first-choice property the original word is reducible exactly when this remaining word is. The series $\Phi,\Psi$ count odd and even run lengths with their orientations. A singleton has just one orientation.

Each marked word with $t$ runs has $t^2$ choices of a first run in the two orders. Such a choice is the same as a pair of linear lists of runs together with the position and the height, modulo $N$, at which the lists start. Hence the number of marked words is $N^2/t^2$ times the number of pairs of linear lists, also if a word has a rotational symmetry. The number $s$ of odd runs is odd since $N$ is odd. Choose their $s$ places among $t$ in position order. Their relative height permutation has $F_s$ choices, each extending to $t!/s!$ orders of all runs. This gives \eqref{cycliccount}.
\end{proof}

\sect{The growth rate}\label{sec:rate}

This section proves Theorem~\ref{rate}. Lemma~\ref{cutting} reduces the count to words with linear adjacency. Lemma~\ref{layers} counts matched words by layers, and Lemmas~\ref{stages} and~\ref{stageexact} count them by stages, which gives the upper bound in Proposition~\ref{explicit}. Lemmas~\ref{bijections}, \ref{starting} and~\ref{gapestimate} prepare the lower bound and are used only for it. This lower bound does not use Sections~\ref{sec:words} and~\ref{sec:walk}. Theorem~\ref{stretched} gives the lower rate again by another route, since $F_N/n!\ge N^{-11}27^ne^{-20n^{1/3}}$, and its proof uses neither Theorem~\ref{rate} nor these three lemmas. So a reader who is mainly interested in Theorems~\ref{airythm} and~\ref{stretched} can skip the lemmas and the lower bound in the proof of Theorem~\ref{rate}. The recurrence \eqref{layerrec} and the second count \eqref{secondcount} are used again in Section~\ref{sec:words}, and the stage sum \eqref{stagesum} in Section~\ref{sec:walk}.

\paragraph{Reduction to linear orders.}
We begin with the passage from cyclic to linear adjacency.

\begin{lemma}\label{cutting}
For every $n\ge0$, with $N=2n+1$, we have
\begin{equation}\label{cutbounds}
                     N L_n\le F_N\le N^2L_n .
\end{equation}
If adjacency is linear in either or both orders on the $N$ entries, the corresponding count lies between $L_n$ and $F_N$.
\end{lemma}

\begin{proof}
Fix one successful reduction per reducible cyclic word. Cut both orders immediately after its survivor and drop that entry. Each deletion is then linear since the survivor was present throughout. The cut word and the survivor's original position and height recover the cyclic word. This gives $F_N\le N^2L_n$.

Conversely, take a word of $2n$ entries that is reducible to the empty word with linear adjacency, and append a new maximum at the end. This gives a cancellable word with its maximum in the last position. By rotation of positions there are exactly $F_N/N$ cancellable words of this kind, so $L_n\le F_N/N$. This proves \eqref{cutbounds}.

For the last statement, every pair that is available with linear adjacency in one or both orders is also available cyclically, so the count is at most $F_N$. The words with an appended maximum reduce with linear adjacency in both orders, so the count is at least $L_n$.
\end{proof}

With linear adjacency in either or both orders the exponential rate after division by $n!$ is therefore unchanged.

\paragraph{Counting by layers.}
For the upper bound we allow a word to be counted more than once, namely once for each successful matching. Repeated peeling, as defined in Section~\ref{sec:statements}, removes all pairs of a matched word and gives unique layers. Indeed disjoint available pairs stay available and can be moved to the front of any successful order. Every reducible word has at least one successful matching, so $L_n\le A_n(1)$. The inequality can be strict: the word $1\,2\,3\,4$ has three available pairs and two successful matchings, with two and one exposed pairs respectively.

\begin{lemma}\label{layers}
For a matched word with $r$ pairs, $k$ of them exposed, call a choice of $d$ gaps in each of the two orders, with repetitions allowed and without regard to order, \emph{admissible} if for each exposed pair the interior gap in at least one order is chosen. The number $D(r,d,k)$ of admissible choices depends only on $r,d,k$, and
\[
 D(r,d,k)=[x^d y^d]\frac{(x+y-xy)^k}{(1-x)^{2r+1}(1-y)^{2r+1}}.
\]
For $k=0<r$ there is no such word, and $D(r,d,0)$ is defined by this formula. For $n\ge1$ we have
\begin{gather}
 A_{n,d}=2^d d!\sum_{k=0}^r A_{r,k}D(r,d,k),\qquad 1\le d\le n,\quad r=n-d,\label{layerrec}\\
 \sum_d\binom dj A_{n,d}
   =2^j j!\binom{2n-j}j^{\!2} A_{n-j}(1),\qquad 0\le j\le n .\label{secondcount}
\end{gather}
\end{lemma}

\begin{proof}
Given $r=n-d$ residual pairs with $k$ exposed, insert $d$ new adjacent pairs into the $2r+1$ gaps in each order, allowing repetitions. Each old exposed pair must be separated by an insertion in at least one of its two interior gaps, since otherwise it would still be exposed after the insertion. So the choices of gaps are those counted by $D(r,d,k)$. The two interior gaps of an exposed pair form a \emph{paired gap}. In the generating function each of the $k$ paired gaps contributes $(1-x)^{-1}(1-y)^{-1}-1$, so all coefficients of the combined series are nonnegative. Matching and orienting the new blocks gives
\eqref{layerrec}. Indeed insertion cannot create adjacency between old entries, and removing the exposed matched pairs recovers both gap lists, the residual matching, the bijection and the orientations.

For \eqref{secondcount} mark $j$ of the exposed matched pairs and remove only these. What remains is an arbitrary matched word with $n-j$ pairs. Conversely, $j$ marked pairs can be inserted into the $2(n-j)+1$ gaps of each order, with repetitions allowed and without a further condition. This gives $\binom{2n-j}j^{\!2}$ choices of gaps, $j!$ bijections and $2^j$ orientations, and hence \eqref{secondcount}.
\end{proof}

\paragraph{Counting by stages.}
The explicit upper bound comes from a second way to build a matched word, by alternating nesting.
Draw the matched pairs as arcs in each of the two linear orders.
In either order crossing arcs would prevent the first of them from being deleted.
Moreover an inner arc must be deleted before the arc that contains it, so strict nestings in the two orders together have no directed cycle.

Let $S_i$ be the height order for odd $i$ and the position order for even $i$.
A pair has \emph{stage} $i$ if $i$ is the maximum length of a chain of pairs
$x_1,\ldots,x_i$ ending there in which $x_{j+1}$ lies strictly inside $x_j$ in $S_j$.
Figure~\ref{fig:stages} shows an example.

Let $\mathrm{Cat}(z)$ be the power series with $\mathrm{Cat}(z)=1+z\,\mathrm{Cat}(z)^2$. It counts noncrossing matchings by the number of pairs, by splitting at the partner of the first endpoint. Put $b(p,k)=[z^k]\mathrm{Cat}(z)^p$.

\begin{lemma}[Stages]\label{stages}
The stages that occur in a nonempty matched word are $1,\ldots,s$ for some $s\ge1$. Write $k_i$ for the number of pairs of stage $i$, and put $k_0=1$ and $m_i=\sum_{j=1}^ik_j$. The matched word is determined by the following data for $i=1,\ldots,s$, where $k=k_i$ and $m=m_{i-1}$.
\begin{enumerate}
\item[(a)] The distribution of the $k$ arcs of stage $i$, as blocks of two consecutive entries in $S_i$, among the $2m+1$ gaps left by the earlier stages. There are $\binom{2m+k}k$ possibilities.
\item[(b)] Noncrossing matchings with $k$ arcs in total inside the $k_{i-1}$ arcs of stage $i-1$ in the other order, or inside the whole line if $i=1$. There are $b(k_{i-1},k)$ possibilities.
\item[(c)] A bijection between the $k$ blocks in $S_i$ and the $k$ arcs in the other order, with an orientation for each pair. There are $2^kk!$ possibilities.
\end{enumerate}
\end{lemma}

\begin{proof}
We use two facts on nesting.
\begin{enumerate}
\item[(N1)] Inside a stage-$i$ arc in $S_i$ every pair has stage at least $i+1$, by appending it.
\item[(N2)] In the other order every pair inside a stage-$i$ arc has stage at least $i$. For $i>1$ replace the last pair in the chain by the inner pair, and for $i=1$ this is automatic.
\end{enumerate}
Call the arcs of stage $i$ new. Arcs do not cross, so a pair with an endpoint between the two endpoints of a new arc in $S_i$ lies strictly inside it and has stage at least $i+1$ by (N1). Consequently, among stages through $i$ the new arcs have consecutive endpoints in $S_i$.
For $i>1$, in $S_{i-1}$ take the outermost stage-$i$ arc containing a given new arc, possibly itself.
The penultimate pair of a longest chain to this outermost arc has stage at least $i-1$.
Let $j$ be its stage. The outermost arc lies inside it in $S_{i-1}$, so (N1) gives $i\ge j+1$ if $j\equiv i-1$ modulo two, and (N2) gives $i\ge j$ otherwise. Thus $j\le i$, and $j=i$ is excluded by the outermost choice.
Thus each new arc in $S_{i-1}$ lies inside a stage-$(i-1)$ arc.
These containers had consecutive endpoints before stage $i$. Hence they are pairwise disjoint in $S_{i-1}$, the container of a new arc is unique, and the new endpoints inside it fill a single gap between earlier endpoints.

The stages are therefore consecutive. In $S_i$ the $k$ new arcs are blocks that are distributed among the $2m+1$ gaps of the earlier endpoints. In the other order they form noncrossing matchings inside the $k_{i-1}$ containers, with the whole line as a single container at stage one. The numbers of possibilities are as stated.
A bijection between the $k$ blocks in $S_i$ and the $k$ arcs in the other order, with an orientation for each pair, then determines both orders on the pairs of stages through $i$ from those on stages through $i-1$. By induction on $i$ these data recover the matched word, so the encoding is injective.
\end{proof}

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=0.72cm,y=0.72cm,line width=0.9pt]
\foreach \x/\h in {1/3,2/7,3/1,4/2,5/4,6/8,7/6,8/5} {\node[font=\small] at (\x,-0.35) {$\h$};}
\draw[ink!35,line width=0.5pt] (0.5,0)--(8.5,0);
\foreach \a/\b/\c/\s in {1/6/ink/1,2/5/sky/2,7/8/sky/2,3/4/sand/3}
 {\draw[\c] (\a,0) .. controls (\a,{0.55*(\b-\a)+0.1}) and (\b,{0.55*(\b-\a)+0.1}) .. (\b,0);
  \node[font=\scriptsize,fill=white,inner sep=0.8pt] at ({(\a+\b)/2},{0.75*(0.55*(\b-\a)+0.1)}) {$\s$};}
\node[font=\small] at (4.5,-1.05) {position order $S_2$};
\begin{scope}[xshift=7.2cm]
\foreach \x in {1,...,8} {\node[font=\small] at (\x,-0.35) {$\x$};}
\draw[ink!35,line width=0.5pt] (0.5,0)--(8.5,0);
\foreach \a/\b/\c/\s in {3/8/ink/1,4/7/sky/2,5/6/sky/2,1/2/sand/3}
 {\draw[\c] (\a,0) .. controls (\a,{0.55*(\b-\a)+0.1}) and (\b,{0.55*(\b-\a)+0.1}) .. (\b,0);
  \node[font=\scriptsize,fill=white,inner sep=0.8pt] at ({(\a+\b)/2},{0.75*(0.55*(\b-\a)+0.1)}) {$\s$};}
\node[font=\small] at (4.5,-1.05) {height order $S_1=S_3$};
\end{scope}
\end{tikzpicture}
\caption{The arcs of the matched word $3\,7\,1\,2\,4\,8\,6\,5$ with matched pairs of heights $\{3,8\}$, $\{4,7\}$, $\{5,6\}$, $\{1,2\}$. The numbers on the arcs are the stages, so $k_1=1$, $k_2=2$, $k_3=1$. Below the arcs are the heights of the entries. Peeling removes $\{1,2\}$ and $\{5,6\}$ in the first round, then $\{4,7\}$, then $\{3,8\}$.}
\label{fig:stages}
\end{figure}

In fact every choice of the data occurs, so that the stages give an exact formula. For Theorem~\ref{rate} only the inequality $\le$ is needed. Section~\ref{sec:walk} uses the equality.

\begin{lemma}\label{stageexact}
For $n\ge1$, with the sum over all compositions $(k_1,\dots,k_s)$ of $n$, $k_0=1$, $m_i=k_1+\dots+k_i$ and
$b(p,k)=[z^k]\mathrm{Cat}(z)^p=\frac{p}{p+2k}\binom{p+2k}{k}$ for $p\ge1$,
\begin{equation}\label{stagesum}
 A_n(1)=2^n\sum_{(k_1,\dots,k_s)}\ \prod_{i=1}^s b(k_{i-1},k_i)\,\frac{(2m_{i-1}+k_i)!}{(2m_{i-1})!}.
\end{equation}
\end{lemma}

\begin{proof}
The inequality $\le$ is Lemma~\ref{stages}, since $2^kk!\binom{2m+k}k=2^k(2m+k)!/(2m)!$ and $\sum_ik_i=n$.

For $\ge$ we show that every choice of such data occurs. Build the two orders stage by stage. At stage $i$ insert
$k_i$ blocks of two consecutive entries into gaps of the current order $S_i$, insert the endpoints of $k_i$ arcs
forming noncrossing matchings between the two endpoints of the stage-$(i-1)$ arcs in the other order (at this moment
these two endpoints are still consecutive there; at stage one the whole line is the container), and identify blocks
with arcs by the chosen bijection and orientations. Call $i$ the \emph{construction stage} of these pairs.
A block crosses nothing when inserted, the new arcs lie between two consecutive entries, and later insertions cannot
make two existing arcs cross. So no two arcs cross in either order. Let $y$ lie strictly inside $x$ in one of the two
orders, and let $x$ have construction stage $i$. In $S_i$ the pair $x$ was a block, so $y$ was inserted later. In the other order
$x$ was inserted between two consecutive entries, so $y$ has construction stage at least $i$, with equality only for the
nesting of the noncrossing matching in that order. Thus strict nesting in the two orders together never decreases the
construction stage, and within one construction stage it is part of the nesting order of one linear order. It has no
directed cycle. A pair with nothing inside it in either order has adjacent endpoints in both orders, since an entry
between them would belong to a crossing or to an inner arc. Deleting such pairs one at a time shows that the matching
is successful.

It remains to see that the stage of a pair, as defined before Lemma~\ref{stages}, equals its construction stage, since then that lemma recovers the
data, and different data give different matched words. If $x$ has construction stage $i\ge2$, it lies strictly inside
a pair of construction stage $i-1$ in $S_{i-1}$; by induction there is a chain of length $i$ ending at $x$.
Conversely let $x_1,\dots,x_t$ be a chain, $x_{j+1}$ strictly inside $x_j$ in $S_j$. We claim that $x_j$ has
construction stage $h_j\ge j$. This holds for $j=1$. If $h_{j+1}>h_j\ge j$ the claim follows. Otherwise $h_{j+1}=h_j=:h$, and the
nesting takes place in the order $S_{h-1}$, so that $S_j=S_{h-1}$ and $h\not\equiv j$ modulo two; with $h\ge j$ this gives $h\ge j+1$.
\end{proof}

\begin{proposition}\label{explicit}
For every $n\ge0$ we have
\[
 A_n(1)\le\frac{4^nn!}{2n+1}\binom{3n}n .
\]
\end{proposition}

\begin{proof}
For $n=0$ both sides are one. Let $n\ge1$ and use \eqref{stagesum}.
With $k=k_i$ and $m=m_{i-1}$ the factor of stage $i$ apart from $b(k_{i-1},k)$ is
\[
 2^k\frac{(2m+k)!}{(2m)!}
 =2^k\prod_{j=1}^k(2m+j)\le 4^k(m+k)!/m!.
\]
The factorials telescope. To sum $\prod_i b(k_{i-1},k_i)$ over compositions by total size,
let $Y_p(x)$ be this series with $k_0=p$, including the empty composition.
Then $Y_0=1$ and $Y_p=\sum_{k\ge0} b(p,k)x^kY_k$, which determines the coefficients recursively.
The solution is $Y_p=Y^p$ with $Y=\mathrm{Cat}(xY)=1+xY^3$.
By Lagrange inversion,
\[
 A_n(1)\le 4^n n![x^n]Y
 =\frac{4^n n!}{2n+1}\binom{3n}{n}. \qedhere
\]
\end{proof}

\paragraph{Words with forced layers.}
For the lower bound we require every available pair to be matched at each round. Let $\mathcal C$ be the set of matched words with this property. Peeling all available pairs now recovers the matching from the word. Hence at most $L_n$ matched words with $2n$ entries belong to $\mathcal C$.

\begin{lemma}\label{bijections}
Let $d\ge12$, and let an element of $\mathcal C$ and an admissible choice of $d$ gaps in each order, as in Lemma~\ref{layers}, be given. Among the $d!$ bijections between the $d$ blocks in position and the $d$ blocks in height there are at least $d!/(2d^{24})\ge d^{-25}d!$ for which, with every one of the $2^d$ orientations, the available pairs of the new word are exactly the $d$ new pairs. The new matched words then lie in $\mathcal C$. For fixed $d$, two such words are different whenever they differ in the element of $\mathcal C$, in the choice of gaps, in the bijection or in the orientations.
\end{lemma}

\begin{proof}
Treat old entries as singletons and each new pair as a block. Two old entries adjacent in both orders would already have been available in the residual word, hence matched and blocked on insertion. We call two objects, at least one of them a new block, in \emph{conflict} if they are neighbors in both object orders. It suffices to avoid conflicts. For a uniform bijection the expected number of conflicts is at most six. Each new position block has at most four forbidden images from neighboring singletons, and each of at most $d-1$ neighboring pairs of new blocks has probability at most $2/d$ of mapping to neighbors. At least half the bijections have at most twelve conflicts.

Let $P$ be a block in a conflict. We swap its image in the height order with the image of another block $P'$, which is chosen as follows. Exclude $P$ itself and the at most two blocks next to $P$ in position. The image of $P'$ must not be next in height to one of the at most two position neighbors of $P$. This excludes at most four blocks. Moreover $P'$ must not be next in position to one of the at most two height neighbors of $P$. This excludes at most four more. So at most $3+4+4=11$ blocks are excluded, and $d\ge12$ leaves a choice for $P'$. After the swap neither $P$ nor $P'$ is in a conflict, and all pairs of other objects are unchanged. Thus twelve swaps suffice. Fix a rule for choosing each swap. The repaired bijection and the ordered list of swaps recover the input, with at most $\sum_{j=0}^{12}\binom d2^j\le d^{24}$ lists. This proves the claimed bound. Peeling all available pairs once recovers the element of $\mathcal C$, the gaps, the bijection and the orientations, so distinct data give distinct words.
\end{proof}

\begin{lemma}\label{starting}
For every $\eps>0$ there is an even number $\ell\ge12$ such that for all large $m$ the set $\mathcal C$ contains at least $m!\,16^me^{-\eps m}$ matched words with $2m$ entries and exactly $\ell$ exposed pairs.
\end{lemma}

\begin{proof}
We fix a sufficiently large even $\ell\ge12$ and use Lemma~\ref{bijections} for every layer. Start with a layer of size in $[\ell,2\ell)$ congruent to $m$ modulo $\ell$, then add layers of size $\ell$. The initial layer itself is formed by inserting into the empty word. The first subsequent insertion can block every old pair by assigning at most $\ell$ to either side. This leaves exactly $\ell$ exposed pairs. At every later insertion choose $\ell/2$ old pairs to block on each side. Put one new pair in each designated interior gap and distribute the other $\ell/2$ among the $2r+1-\ell$ gaps outside the old exposed pairs on that side. The two lists recover the chosen sides. This gives $\binom{\ell}{\ell/2}\binom{2r-\ell/2}{\ell/2}^2$ distinct gap choices. As $r\to\infty$ for fixed $\ell$, the growth factor divided by $(r+\ell)!/r!$ is at least
\[
 (1-o(1))\ell^{-25}\,2^\ell \ell!\binom{\ell}{\ell/2}
 \frac{2^\ell}{((\ell/2)!)^2}
 =(1-o(1))\ell^{-25}4^\ell\binom{\ell}{\ell/2}^{\!2}.
\]
The limiting factor has $\ell$th root tending to $16$. Choose $\ell$ so this root exceeds $16e^{-\eps/2}$. With $\ell$ fixed the logarithms of the $1-o(1)$ factors sum to $o(m)$ by averaging. The finitely many initial steps for each residue class have fixed positive cost. This proves the assertion.
\end{proof}

\paragraph{Larger layers.}
The next lemma estimates the number of choices of gaps for large layers.

\begin{lemma}\label{gapestimate}
Fix $0<p<1$ and put $q=1-p$ and $v=1-q^2$. Let $r,d,k$ be integers depending on $n$ such that $r/n$, $d/n$, $k/n$ have positive limits, $k\le r$ and
\begin{equation}\label{cancelbalance}
 d=2rp/q+kq/(1+q)+O(1).
\end{equation}
Then
\[
 D(r,d,k)\ge e^{-o(n)}p^{-2d}q^{-4r}v^k .
\]
Here $p$ does not depend on $n$, and $o(n)$ may depend on $p$, on the limits and on the implied constant in \eqref{cancelbalance}.
\end{lemma}

\begin{proof}
Put independent geometric occupancies $\Pro\{j\}=qp^j$ on the gaps and condition each paired gap on at least one positive occupancy. Within such a pair the probabilities of only the first, only the second, and both positive are $q/(1+q),q/(1+q),p/(1+q)$. By Stirling's formula the three category counts can be fixed within two of their means at cost $e^{-o(n)}$. Given the categories, on each side subtract one in the required positive gaps. The remaining free occupancies are again independent geometrics, with all unpaired gaps free. The total before subtraction has conditional mean $2rp/q+kq/(1+q)+O(1)$. The probability of the exact total $d$ on each side is $e^{-o(n)}$, by Stirling applied to $\binom{h+s-1}s q^h p^s$ for the sum $s=hp/q+O(1)$ of $h$ free occupancies. Each admissible configuration with both totals $d$ has probability $q^{4r+2}p^{2d}/v^k$, giving the estimate.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{rate}]
\textbf{Upper bound.} By Lemma~\ref{cutting}, the inequality $L_n\le A_n(1)$ and Proposition~\ref{explicit},
\[
 F_N\le N^2A_n(1)\le N\,4^n n!\binom{3n}{n}\le N\,27^n n!,
\]
where the last step bounds one term of $(1/3+2/3)^{3n}$ by one. This proves the finite bound and the upper rate.

\textbf{Lower bound.} Lemma~\ref{starting} gives the rate $16$. To raise the rate from $16$ to $27$, choose successive layer sizes so the factorial and occupancy factors telescope. Put $\mu=4/27$. Define auxiliary quantities $u$ and $\Lambda(u)$ through a parameter $\alpha$ by
\[
 u=1-\alpha^2(1-\alpha)/\mu,\qquad \Lambda(u)=27\alpha^4/(2\alpha-1),\qquad 2/3\le \alpha\le1 .
\]
Here $u$ increases from zero to one, $\Lambda(0)=16$ and $\Lambda(1)=27$. The equation for $\alpha$ is the same cubic as for the ternary tree series $Y$ in the proof of Proposition~\ref{explicit}, with $\alpha=1/Y(\mu(1-u))$. Set
\[
 \alpha_0=1,\quad \alpha_{i+1}=1-\mu/\alpha_i^2,\quad
 u_i=1-\alpha_i^2(1-\alpha_i)/\mu,\quad
 n_i=\lfloor(2\alpha_i-1)n\rfloor,\quad d_i=n_i-n_{i+1}.
\]
The map $\alpha\mapsto1-\mu/\alpha^2$ is increasing and fixes $2/3$. Since
$\alpha_i-\alpha_{i+1}=(\alpha_i-2/3)^2(\alpha_i+1/3)/\alpha_i^2=\mu u_i/\alpha_i^2$,
we have $\alpha_i\downarrow2/3$ and $u_i\downarrow0$. Fix $\eps>0$ and $I$, let $\ell$ be the number given by Lemma~\ref{starting} for this $\eps$, and start with the matched words of that lemma for $m=n_I$. Add layers of size $d_i$ for $i=I-1,\ldots,0$. Put $r=n_{i+1}$, $d=d_i$, $k=d_{i+1}$, $q=\alpha_{i+1}/\alpha_i$ and $p=1-q$. Then $v=1-q^2=u_{i+1}$ since $1-\alpha_{i+1}=\mu/\alpha_i^2$.

For $i<I-1$, step $i+1$ left exactly $k=d_{i+1}$ exposed pairs. We block these at step $i$, leaving $d_i$ newly exposed pairs. At the first step only $\ell$ need blocking. For large $n$ we have $\ell\le d_I\le n_I$. In each order $2n_I+1-\ell\ge d_I-\ell$ gaps are not interior gaps of exposed pairs. In a way fixed for each residual word, choose $d_I-\ell$ of them in each order, join each chosen position gap with one chosen height gap, and require that at least one gap of each such pair is chosen too. The restricted choices number exactly $D(r,d,k)$ with $k=d_I$, since the generating function in the proof of Lemma~\ref{layers} depends only on the number of paired gaps.

Before rounding, the right side of \eqref{cancelbalance} divided by $2n$ is
\[
 (2\alpha_{i+1}-1)\frac{\alpha_i-\alpha_{i+1}}{\alpha_{i+1}}
 +\frac{\mu(1-q^2)}{\alpha_{i+1}^2}\frac{q}{1+q}
 = \alpha_i-\alpha_{i+1}.
\]
This proves \eqref{cancelbalance}. We also have
\[
 \frac{p^2}{2u_i}=\frac{d}{n_i \Lambda(u_i)}+O(n^{-1}),\qquad
 \frac{q^4}{\Lambda(v)}=\frac{r}{n_i \Lambda(u_i)}+O(n^{-1}).
\]
Since $I$ is fixed, all three sizes $d,r,k$ grow proportionally to $n$, so $d\ge12$ for large $n$. By Lemma~\ref{bijections}, whose factor $d^{-25}$ is $e^{-o(n)}$, and the estimate for $D(r,d,k)$ in Lemma~\ref{gapestimate}, the number of extensions per word is at least $e^{-o(n)}2^d d!\,p^{-2d}q^{-4r}v^k$. The two identities and Stirling's formula give
\[
 2^d d!\,p^{-2d}q^{-4r}v^k
 = e^{O(\log n)}\frac{n_i! \Lambda(u_i)^{n_i} u_{i+1}^{d_{i+1}}}
 {n_{i+1}!\Lambda(u_{i+1})^{n_{i+1}} u_i^{d_i}} .
\]
Multiplication cancels the intermediate factors. Using $u_0=1$ gives
\[
 \frac{L_n}{n!}\ge
 e^{-\eps n-o(n)}27^n
 \left(\frac{16}{\Lambda(u_I)}\right)^{n_I}u_I^{d_I}.
\]
Since $\alpha_I-\alpha_{I+1}=\mu u_I/\alpha_I^2$, we have
$\lim_{I\to\infty}\lim_{n\to\infty}(d_I/n)\log u_I=0$.
Also $\Lambda(u_I)\to \Lambda(0)=16$ and $n_I/n\le1$. Take $n$th roots, then let $n$, $I$ tend to infinity in order and $\eps$ decrease to zero. With $F_N\ge NL_n$ this proves the lower rate.
\end{proof}

\sect{Words and matched words}\label{sec:words}

This section compares $L_n$ with $A_n(1)$ and proves part (ii) of Theorem~\ref{airythm}. We begin with a recurrence for $A_n(1)$ with one index.
Summing the second count \eqref{secondcount} with signs $(-1)^j$ over
$0\le j\le n$ gives $\sum_dA_{n,d}(1-1)^d=0$ for $n\ge1$, since every successful matching has $d\ge1$. Hence
\begin{equation}\label{urec}
 U_0=1,\qquad U_n=\sum_{j=1}^n(-1)^{j+1}\binom{2n-j}{j}^{\!2}j!\,U_{n-j}\quad(n\ge1),
\end{equation}
so that the sequence $U_0,U_1,\dots$, which begins with $1$, $1$, $7$, $109$, $2\,767$, $99\,385$, $4\,662\,859$, is computable with $O(n^2)$ arithmetic operations.

Recall from Section~\ref{sec:rate} that $\mathcal C$ is the set of matched words in which at every round of the
peeling into layers every available pair of the current word is matched. For such a matched word each layer consists of
all available pairs of the current word, so the word determines the matching. With $C_{n,d}$ the number of elements
of $\mathcal C$ with $n$ matched pairs, $d$ of them exposed, we get $L_n\ge\sum_dC_{n,d}$.

\begin{proposition}\label{layercompare}
For all $n\ge1$ and $1\le d\le n$ we have $C_{n,d}\ge(2n+1)^{-\beta}A_{n,d}$. Hence
$(2n+1)^{-\beta}A_n(1)\le L_n\le A_n(1)$.
\end{proposition}

\begin{proof}
Fix an element of $\mathcal C$ with $r=n-d$ pairs, $k$ of them exposed. As in the layer recurrence
\eqref{layerrec}, an extension is given by occupancies $c_g,c'_g\ge0$ of the $2r+1$ gaps of each order with
$\sum c_g=\sum c'_g=d$, such that each exposed pair has a positive occupancy in its interior gap in at least one order,
a bijection $\sigma$ from the $d$ position blocks to the $d$ height blocks, and an orientation of each block. There are
$D(r,d,k)$ admissible $(c,c')$. If $k>2d$ there is none, and such $k$ contribute nothing to \eqref{layerrec}. So let $k\le2d$.

\textbf{Candidates.} In each order list the \emph{objects}, namely old entries and new blocks. A \emph{candidate} is a pair of
objects, not both old, which are neighbors in both lists. Suppose that two entries of the new word belong to different
objects and are adjacent in both orders. Then the two objects are neighbors in both lists. They are not both old: otherwise the
two entries would be an available pair of the old word, hence an exposed matched pair, and such a pair is separated by a block in
one of the orders. So the two entries are the facing entries of a candidate. If this happens for no candidate, the available
pairs of the new word are exactly the $d$ new blocks; peeling them returns the old word, so the new matched word lies in $\mathcal C$
and has $d$ exposed pairs.

Call a block \emph{increasing} if its left entry is its lower entry. Let $O$ be a candidate partner of a block $P$.
If $O$ is to the left of and below $P$, or to the right and above, the facing entries are adjacent in both orders exactly when
$P$, and $O$ if it is a block, are increasing. In the two other cases this happens exactly when they are decreasing.
A block has at most one neighbor on each side in each order. If it has two candidate partners, one is on its left and the
other on its right, and one is below and the other above. So all candidates containing a given block require the same
orientation of it. Let $Q$ be the number of blocks contained in some candidate. Giving each of them the other orientation, and
the remaining blocks any orientation, leaves no pair of facing entries adjacent in both orders. So for given $(c,c',\sigma)$ at least $2^{d-Q}$
orientations give an element of $\mathcal C$.

\textbf{The mean of $Q$.} Let $(c,c')$ be uniform among the admissible choices and $\sigma$ uniform. A block has at most two old
neighbors in position, and each of these has at most two neighboring blocks in height. So a block has an old partner
with probability at most $4/d$. At most $d-1$ pairs of blocks are neighbors in position, at most $d-1$ in height, and a given
pair is mapped to a given pair with probability $2/(d(d-1))$. So $\E Q\le4+2\cdot2=8$.
Next, given $c'$, the occupancies $c$ are uniform subject to $c_g\ge1$ at the interior gaps of the exposed pairs not
blocked by $c'$. Subtracting one there leaves a uniform weak composition of some $d'\le d$ into $2r+1$ parts, so every other gap
is occupied with probability $d'/(d'+2r)\le p:=d/(2r+d)$, and the same holds with the two orders exchanged.
An old entry $e$ is a candidate partner of a block only if a gap next to $e$ is occupied in position and a gap next to $e$
is occupied in height. If $e$ belongs to no exposed pair this
has probability at most $4p^2$. If it does, the four combinations of interior and exterior gaps have probabilities at most
$p,p,p,p^2$. For the two interior gaps this is seen as follows. If the height gap is occupied, the pair is already blocked there, so the position gap is not forced and is occupied with conditional probability at most $p$. The bijection matches the two blocks next to $e$ with probability $1/d$. Hence the expected number of blocks with an
old partner is at most
\[
 \frac1d\bigl[(2r-2k)4p^2+2k(3p+p^2)\bigr]\le4p+12p+4p^2\le\frac{20d}{2r+1}.
\]
Given $c$, the expected number of pairs of blocks which are neighbors in height is at most $jd'/(2r+1)+d'(d'-1)/(d'+2r)\le(jd'+d'^2)/(2r+1)=dd'/(2r+1)\le d^2/(2r+1)$,
where $j$ is now the number of height gaps with occupancy forced by $c$, and $d'=d-j$. The first of these inequalities uses $d'+2r\ge2r+1$ for $d'\ge1$; for $d'=0$ both of its sides vanish. So for $d\ge2$ the expected number of blocks with a partner block is at most
$2\cdot(d-1)\cdot\frac{2}{d(d-1)}\cdot\frac{d^2}{2r+1}=4d/(2r+1)\le5d/(2r+1)$, and for $d=1$ there is none. We use $5d/(2r+1)$, since the resulting total constant $25$ is convenient below. Altogether
\[
 \E Q\le\min\Bigl(8,\frac{25d}{2r+1}\Bigr).
\]

\textbf{Induction.} By Jensen's inequality, at least $2^dd!\,D(r,d,k)\,2^{-\E Q}$ of the extensions lie in $\mathcal C$.
Different data give different matched words. With the layer recurrence
\eqref{layerrec} and induction on $n$, starting from the empty word with $C_{0,0}=A_{0,0}=1$,
\[
 C_{n,d}\ge2^{-\min(8,\,25d/(2r+1))}\sum_kC_{r,k}\,2^dd!\,D(r,d,k)\ge2^{-\min(8,\,12.5y)}(2r+1)^{-\beta}A_{n,d},
 \qquad y=\frac{2d}{2r+1}.
\]
Since $2n+1=(2r+1)(1+y)$, it remains to check $\min(8,12.5y)\log2\le\beta\log(1+y)$. For $y\ge0.64$ this is the
definition of $\beta$. For $y\le0.64$ it follows from $\log(1+y)/y\ge\log(1.64)/0.64$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{airythm}, part (ii)]
The first chain of inequalities is Proposition~\ref{layercompare}. With $NL_n\le F_N\le N^2L_n$ from \eqref{cutbounds} it gives the second one.
\end{proof}

\sect{A weighted walk and explicit bounds}\label{sec:walk}

By Theorem~\ref{airythm}(ii) it is enough to estimate $A_n(1)$, which is given by the stage sum \eqref{stagesum}. In this section we build the stages one pair at a time. This turns the stage sum into the expected weight of a random walk with steps $-1$ and $+2$. We then prove Theorem~\ref{stretched}. The letters $p$, $u$, $v$, $x$, $y$ and $\ell$ are used anew from here on.

\paragraph{The walk.}
A \emph{state} is a triple $(T;j,p)$ of integers with $T\ge1$, $0\le j\le T-1$ and $0\le p\le T$. We always write $v=j+p$, so $v\le2T-1$. The states $(T;j,0)$ and $(T;0,j)$ are regarded as the same state. All functions of states that occur below take equal values at the two. So a state with $v\ge1$ can be written with $p\ge1$, and this is always done when a step from it is considered. We call $T$ the \emph{level}. Later $T-1$ will be the number of pairs inserted so far, $j$ the number of those in the current stage, and $p$ the number of places that still have to be closed, namely the unfinished places of the previous stage together with the open pairs of the current stage. Consider the random walk on states which from a state with $v\ge1$ goes
\begin{align*}
 &\text{to }(T;j,p-1)\text{ with probability }\tfrac23\quad(\text{closing}),\\
 &\text{to }(T+1;j+1,p+1)\text{ with probability }\tfrac13\quad(\text{insertion}),
\end{align*}
and which stops when $v=0$. Under a closing $v$ decreases by $1$, and under an insertion it increases by $2$. The conditions $j\le T-1$ and $p\le T$ are preserved. Give an insertion from $(T;j,p)$ the weight $1-\frac{j+1}{2T}$, which lies in $[\frac12,1]$, and define for functions $\varphi$ of states
\begin{equation}\label{op}
 (\T\varphi)(T;j,p)=\tfrac23\,\varphi(T;j,p-1)+\tfrac13\Bigl(1-\frac{j+1}{2T}\Bigr)\varphi(T+1;j+1,p+1)\qquad(v\ge1).
\end{equation}

For $T\le n+1$ let $H_n(T;j,p)$ be the solution of $\T H_n=H_n$ (for $T\le n$, $v\ge1$) with $H_n(T;0,0)=0$ for $T\le n$ and $H_n(n+1;j,p)=(\frac23)^{j+p}$. It is determined by downward induction on $T$ and, at a fixed level, upward induction on $v$.

\begin{lemma}\label{walk}
For $n\ge1$ we have $A_n(1)=\frac32\,27^nn!\,H_n(1;0,1)$.
\end{lemma}

\begin{proof}
By the ballot theorem $b(p,k)$ is the number of sequences of $k$ letters $+$ and $p+k$ letters $-$ for which a counter that starts at $p$, increases by one at each $+$ and decreases by one at each $-$ reaches $0$ only at the end. Read stage $i$ of \eqref{stagesum} as such a sequence with $p=k_{i-1}$. After $j$ letters $+$ give the next $+$ the weight $2(2m_{i-1}+j+1)$. The product of these weights is $2^{k_i}(2m_{i-1}+k_i)!/(2m_{i-1})!$. So $A_n(1)$ is the total weight of the concatenated sequences. Describe a position in such a sequence by $T=1+{}$the number of letters $+$ so far, by the number $j$ of letters $+$ in the current stage and by the counter $p$. A new stage starts when $p=0$, and then $(j,0)$ becomes $(0,j)$. A stage without a letter $+$ is not allowed before the $n$th letter $+$, and after the $n$th letter $+$ the rest of the sequence is determined. As $m_{i-1}=T-1-j$, the weight of a letter $+$ is $2(2(T-1-j)+j+1)=4T(1-\frac{j+1}{2T})$. Hence the total weight $R(T;j,p)$ of all completions satisfies $R(n+1;j,p)=1$, $R(T;0,0)=0$ for $T\le n$ and, for $T\le n$ and $p\ge1$,
\[
 R(T;j,p)=R(T;j,p-1)+4T\Bigl(1-\frac{j+1}{2T}\Bigr)R(T+1;j+1,p+1),
\]
and $A_n(1)=R(1;0,1)$. Put $R(T;j,p)=27^{\,n+1-T}\frac{n!}{(T-1)!}\bigl(\frac32\bigr)^{j+p}H(T;j,p)$. Then the first term contributes $\frac23H$ and the second $4\cdot\frac1{27}\cdot\frac94=\frac13$ times its weight, so $H=H_n$.
\end{proof}

The next lemma is used many times below.

\begin{lemma}[Comparison]\label{comparison}
Let $T'\le T''$, and let $\varphi,\psi$ be functions on the states with $T'\le T\le T''$ such that $\T\varphi\le\varphi$ and $\T\psi\ge\psi$ for $T'\le T<T''$, $v\ge1$. If $\varphi\ge\psi$ on the level $T''$ and at the states with $v=0$, then $\varphi\ge\psi$.
\end{lemma}

\begin{proof}
The function $\chi=\varphi-\psi$ satisfies $\chi\ge\T\chi$ for $T'\le T<T''$, $v\ge1$, and the coefficients in \eqref{op} are positive. So the induction that determines $H_n$, downward on $T$ and upward on $v$ at a fixed level, gives $\chi\ge0$.
\end{proof}

We call $\varphi$ an \emph{upper solution} and $\psi$ a \emph{lower solution}.

\paragraph{The lower bound.}
The lower solution in the next proof lives on a strip $0\le v\le V$ whose width $V$ grows like $T^{1/3}$.

\begin{proposition}\label{lowerexp}
For every $n\ge1$ we have $A_n(1)\ge27^nn!\,e^{-20n^{1/3}}$.
\end{proposition}

\begin{proof}
\textbf{A polynomial.} For $V\ge6$ put $P_V(v)=u+u^2/V^2$ with $u=v(V-v)$. We use four properties.
\begin{enumerate}
\item[(P1)] If $0\le v\le V\le V'$, then $0\le P_V(v)\le P_{V'}(v)$, since $P_V(v)=v(V-v)+v^2(1-v/V)^2$.
\item[(P2)] If $1\le v\le V$, then
\[
 \tfrac23P_V(v-1)+\tfrac13P_V(v+2)=P_V(v)-\frac{12u+4(V-2v)-6}{V^2}\ge\Bigl(1-\frac{16}{V^2}\Bigr)P_V(v).
\]
The equality is Taylor's formula. A step that is $-1$ with probability $\frac23$ and $+2$ with probability $\frac13$ has the moments $0,2,2,6$, and the derivatives are $P_V''=-12u/V^2$, $P_V'''=-12(V-2v)/V^2$ and $P_V''''=24/V^2$. The inequality holds because $u\le P_V(v)$ and $V-2v\le V-v\le u$.
\item[(P3)] If $v\le V<v+2$, then $P_V(v+2)\le0$. Indeed $u$ taken at $v+2$ lies in $[-2(V+2),0]$, and $2(V+2)\le V^2$.
\item[(P4)] If $0\le v\le V-2$, then $v\,P_V(v+2)\le(v+2)P_V(v)$. Indeed $P_V(v)/v=(V-v)+v(V-v)^2/V^2$ has the derivative $-1+(V-v)(V-3v)/V^2\le0$ on $0<v\le V$.
\end{enumerate}

\textbf{The lower solution.} For a state put $y=(3T-v)^{1/3}$ and $V=6y$. As $v\le2T-1$, we have $3T-v\ge T+1\ge2$, so $V\ge6$. Let
\[
 \psi(T;j,p)=e^{11y}P_V(v)\quad\text{if }v\le V,\qquad \psi(T;j,p)=0\quad\text{if }v>V.
\]
This function depends only on $T$ and $v$, it is nonnegative, and it vanishes at $v=0$. We claim that $\T\psi\ge\psi$ at all states with $v\ge1$. This is clear if $v>V$. Let $1\le v\le V$. A closing and an insertion both increase $3T-v$ by $1$. So after the step $y$ and $V$ are replaced by $z=(y^3+1)^{1/3}$ and $V'=6z$. The value of $\psi$ is then $e^{11z}P_{V'}(v-1)$ after a closing. After an insertion it is $e^{11z}P_{V'}(v+2)$ if $v+2\le V'$, and $0$ otherwise. We show that
\begin{equation}\label{lossV}
 \T\psi\ge e^{11z}(1-\Delta)P_{V'}(v),\qquad \Delta=\frac{V'}{2(z^3-3+V')}+\frac{16}{V'^2}.
\end{equation}
If $v+2>V'$, then $P_{V'}(v+2)\le0$ by (P3), and (P2) gives $\frac23P_{V'}(v-1)\ge(1-16/V'^2)P_{V'}(v)$. Let $v+2\le V'$. Then the weight of the insertion costs $\frac{j+1}{6T}P_{V'}(v+2)$. Here $j+1\le v$, since $p\ge1$, and $3T=y^3+v=(z^3-3)+(v+2)$ with $z^3\ge3$. By (P4)
\begin{align*}
 \frac{j+1}{6T}P_{V'}(v+2)&\le\frac{v}{2(z^3-3+v+2)}P_{V'}(v+2)\le\frac{v+2}{2(z^3-3+v+2)}P_{V'}(v)\\
 &\le\frac{V'}{2(z^3-3+V')}P_{V'}(v),
\end{align*}
and with (P2) this proves \eqref{lossV}. Put $q=z^2$. Then $q\ge3^{2/3}>2$ and $3/z\le3^{2/3}<2.1$, so
\[
 \Delta=\frac{3}{q+6-3/z}+\frac4{9q}\le\frac3{q+3.9}+\frac4{9q}.
\]
Moreover $z-y=(z^2+zy+y^2)^{-1}\ge\frac1{3q}$, and $e^{\xi}\ge1+\xi+\frac12\xi^2$ for $\xi\ge0$. With $q=2+t$, $t\ge0$, we get
\begin{align*}
 e^{11(z-y)}(1-\Delta)-1&\ge\Bigl(1+\frac{11}{3q}+\frac{121}{18q^2}\Bigr)\Bigl(1-\frac3{q+3.9}-\frac4{9q}\Bigr)-1\\
 &=\frac{360t^3+12948t^2+42137t+16486}{162(2+t)^3(10t+59)}>0 .
\end{align*}
Here the second factor of the product is positive, since the product exceeds $1$. So $\T\psi\ge e^{11y}P_{V'}(v)\ge e^{11y}P_V(v)=\psi$ by (P1). This proves the claim.

\textbf{Conclusion.} Let $n\ge1$ and $w=(3n+2)^{1/3}$. At a state of level $n+1$ with $1\le v\le V$ we have $y\le w$ and $V\le6w$. Since $u\le V^2/4$, we have $P_V(v)\le\frac5{16}V^2\le\frac{45}4w^2$. Moreover $(\frac32)^v\le e^{0.41\cdot6w}$. So with
\[
 D=\frac{4}{45w^2}\,e^{-13.46w}
\]
we have $D\psi\le(\frac23)^v=H_n$ at these states. At the states of level $n+1$ with $v>V$, and at $v=0$ on every level, we have $D\psi=0\le H_n$. By Lemma~\ref{comparison} we have $H_n(1;0,1)\ge D\psi(1;0,1)$. At the state $(1;0,1)$ we have $y=2^{1/3}$ and $P_V(1)\ge V-1\ge1$, so $\psi(1;0,1)\ge e^{11\cdot2^{1/3}}\ge e^{13.85}$. By Lemma~\ref{walk}
\[
 \log\frac{A_n(1)}{27^nn!\,e^{-20n^{1/3}}}\ge13.85-13.46w-2\log w-\log\tfrac{45}4+20n^{1/3} .
\]
Since $(1.45\,n^{1/3}+0.27)^3\ge3n+1.7n^{2/3}+0.31n^{1/3}\ge3n+2$ for $n\ge1$, we have $w\le1.45\,n^{1/3}+0.27$. With $\log w\le\frac w7+1$ the right side is at least
\[
 13.85-2-2.43-13.75w+20n^{1/3}\ge5.7+0.06\,n^{1/3}>0. \qedhere
\]
\end{proof}

\paragraph{The upper bound.}
Here we use the stage sum directly and treat a whole stage as one step.

\begin{proposition}\label{upperexp}
For every $n\ge1$ we have
\[
 A_n(1)\le3\cdot27^nn!\,e^{6-2(n+27)^{1/3}}\le3e^6\,27^nn!\,e^{-2n^{1/3}} .
\]
\end{proposition}

\begin{proof}
\textbf{The potential.} For $0\le m\le n$ and $p\ge1$ let $\Sigma(m,p)$ be the sum of the products
\[
 \prod_{i=1}^s2^{k_i}\,b(k_{i-1},k_i)\,\frac{(2M_{i-1}+k_i)!}{(2M_{i-1})!},\qquad k_0=p,\quad M_i=m+k_1+\dots+k_i,
\]
over all compositions $(k_1,\dots,k_s)$ of $n-m$. For $m=n$ only the empty composition occurs, and $\Sigma(n,p)=1$. By \eqref{stagesum} we have $A_n(1)=\Sigma(0,1)$, and for $m<n$
\[
 \Sigma(m,p)=\sum_{k=1}^{n-m}b(p,k)\,2^k\frac{(2m+k)!}{(2m)!}\,\Sigma(m+k,k) .
\]
Put
\[
 y_m=(m+27)^{1/3},\qquad \xi_m=\frac3{5y_m},\qquad u_m=\frac1{1+\xi_m},\qquad \vartheta_m=(1-2\xi_m)(1+\xi_m).
\]
Since $y_m\ge3$, we have $0<\xi_m\le\frac15$ and $0<\vartheta_m\le1$. We claim that for $0\le m\le n$ and $p\ge1$
\begin{equation}\label{potential}
 \Sigma(m,p)\le27^{\,n-m}\,\frac{n!}{m!}\Bigl(\frac32\Bigr)^p\bigl(7-6u_m^p\bigr)e^{2(y_m-y_n)} .
\end{equation}
For $m=0$ and $p=1$ we have $y_0=3$, $\xi_0=\frac15$ and $u_0=\frac56$, so \eqref{potential} is the first inequality of the proposition. The second one is clear.

\textbf{Reduction to one stage.} We prove \eqref{potential} by downward induction on $m$. For $m=n$ it holds since $7-6u_n^p\ge1$. Let $m<n$. As in the proof of Proposition~\ref{explicit}, but keeping one more factor,
\[
 2^k\frac{(2m+k)!}{(2m)!}=4^k\,\frac{(m+k)!}{m!}\prod_{l=1}^k\Bigl(1-\frac l{2(m+l)}\Bigr)
 \le4^k\,\frac{(m+k)!}{m!}\,\exp\Bigl(-\frac{k(k+1)}{4(m+k)}\Bigr),
\]
because $1-\tau\le e^{-\tau}$ and $\frac l{2(m+l)}\ge\frac l{2(m+k)}$. We shall show that for $k\ge1$
\begin{equation}\label{onestage}
 \exp\Bigl(2(y_{m+k}-y_m)-\frac{k(k+1)}{4(m+k)}\Bigr)\bigl(7-6u_{m+k}^k\bigr)\le7-6\vartheta_m^k .
\end{equation}
Insert the induction hypothesis for $\Sigma(m+k,k)$. Since $4\cdot\frac1{27}\cdot\frac32=\frac29$, the bound \eqref{onestage} gives
\[
 \Sigma(m,p)\le27^{\,n-m}\,\frac{n!}{m!}\,e^{2(y_m-y_n)}\sum_{k=1}^{n-m}b(p,k)\Bigl(\frac29\Bigr)^k\bigl(7-6\vartheta_m^k\bigr).
\]
The terms of the sum are nonnegative, so we may sum over all $k\ge0$. This gives $7\,\mathrm{Cat}(\frac29)^p-6\,\mathrm{Cat}(\frac29\vartheta_m)^p$. The series $\mathrm{Cat}(z)=\frac{1-\sqrt{1-4z}}{2z}$ converges for $|z|<\frac14$, and $\frac29<\frac14$. For $0<z\le\frac29$ the two roots of $C=1+zC^2$ have the product $\frac1z\ge\frac92$, and $\mathrm{Cat}(z)$ is the smaller one. For $z=\frac29\vartheta_m$ the number $C=\frac32u_m$ is a root, since
\[
 1+\tfrac29\vartheta_m\cdot\tfrac94u_m^2=1+\frac{1-2\xi_m}{2(1+\xi_m)}=\frac3{2(1+\xi_m)} ,
\]
and it is the smaller one, since $(\frac32)^2<\frac92$. The same calculation with $0$ in place of $\xi_m$ gives $\mathrm{Cat}(\frac29)=\frac32$. So the sum over all $k$ is $(\frac32)^p(7-6u_m^p)$, and \eqref{potential} follows. It remains to prove \eqref{onestage}.

\textbf{One stage.} Put $y=y_m$, $Y=y_{m+k}$ and $\xi=\xi_{m+k}=\frac3{5Y}$, $u=u_{m+k}$, $\vartheta=\vartheta_{m+k}$. The function $(1-2\xi)(1+\xi)=1-\xi-2\xi^2$ decreases in $\xi$, so $\vartheta_m\le\vartheta$, and it is enough to prove \eqref{onestage} with $\vartheta$ in place of $\vartheta_m$. As $m+k\le Y^3$, the exponent in \eqref{onestage} is at most
\[
 \sigma:=2(Y-y)-\frac{k(k+1)}{4Y^3} .
\]
\emph{We claim that $\sigma\le0$ or $\sigma\le\frac k{Y^2}\bigl(\frac23-\frac k{4Y}\bigr)$.} Put $d=Y-y>0$ and $Q=Y^2+Yy+y^2$, so that $k=Y^3-y^3=dQ$ and $Q=3Y^2-3dY+d^2$. If $8dY\le3y$, then $24dY^2\le9Y^2-9dY$ and
\[
 Q(8Y+3)-24Y^3=9Y^2-9dY-24dY^2+8d^2Y+3d^2\ge0 .
\]
Hence $2d=\frac{2k}Q\le\frac{k(8Y+3)}{12Y^3}=\frac{2k}{3Y^2}+\frac k{4Y^3}$, which is the second alternative. Let now $8dY>3y$. Then $8dY>9$, since $y\ge3$. If $Y\le9d$, then $Q\ge3Yy$ gives $dQ^2\ge\frac Y9\cdot9Y^2y^2\ge9Y^3$. If $Y>9d$, then $y>\frac89Y$, $Q>\frac{217}{81}Y^2$ and $dQ^2>\frac98\bigl(\frac{217}{81}\bigr)^2Y^3>8Y^3$. So in both cases $k^2=d^2Q^2\ge8dY^3$, which gives $\sigma\le0$.

If $\sigma\le0$, then \eqref{onestage} holds, because $\vartheta\le1-\xi\le u$. Let $\sigma>0$ and put
\[
 t=\frac kY,\qquad c=\frac k{Y^2},\qquad g=\frac23-\frac t4,\qquad \rho=u^k,\qquad w=\frac{27}{25}\,c=3k\xi^2 .
\]
Then $0<\sigma\le cg$, so $g>0$ and $t<\frac83$. As $Y\ge3$, we have $c\le\frac t3$, hence $cg\le\frac t3\bigl(\frac23-\frac t4\bigr)\le\frac4{27}$ and $e^\sigma\le1/(1-cg)$. Moreover $\vartheta/u=(1-2\xi)(1+\xi)^2=1-3\xi^2-2\xi^3$, and therefore
\[
 \vartheta^k=\rho\,(1-3\xi^2-2\xi^3)^k\le\rho\,e^{-w}\le\frac\rho{1+w} .
\]
So it suffices to show $7-6\rho\le(1-cg)\bigl(7-\frac{6\rho}{1+w}\bigr)$. After multiplication by $1+w$ this becomes
\[
 6\rho w+6\rho\,cg-7(1+w)\,cg=c\Bigl[6\rho\Bigl(\frac{27}{25}+g\Bigr)-7(1+w)g\Bigr]\ge0 .
\]
We have $\rho=(1+\xi)^{-k}\ge e^{-k\xi}=e^{-3t/5}\ge0.36787\,(2-\frac35t)$, since $e^{-\tau}\ge e^{-1}(2-\tau)$. We also have $w\le\frac9{25}t$. So the bracket is at least
\[
 6\cdot0.36787\Bigl(2-\frac{3t}5\Bigr)\Bigl(\frac{131}{75}-\frac t4\Bigr)-7\Bigl(1+\frac{9t}{25}\Bigr)\Bigl(\frac23-\frac t4\Bigr)
 >0.961\,t^2-3.347\,t+3.043>0
\]
for $0<t<\frac83$. The last polynomial has the discriminant $3.347^2-4\cdot0.961\cdot3.043<0$. This proves \eqref{onestage}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{stretched}]
The bounds for $A_n(1)$ are Propositions~\ref{lowerexp} and~\ref{upperexp}. The bounds for $F_N$ follow from Theorem~\ref{airythm}(ii), since $\beta-1<11$.
\end{proof}

\sect{The Airy constant up to a bounded factor}\label{sec:theta}

In this section we prove the following two-sided bound. Its constants are not explicit.

\begin{proposition}\label{theta}
There are constants $0<c<C$ such that for all $n\ge1$
\[
 c\cdot27^nn!\,e^{Ka_1n^{1/3}}n^{-7/12}\le A_n(1)\le C\cdot27^nn!\,e^{Ka_1n^{1/3}}n^{-7/12}.
\]
\end{proposition}

The method is that of Elvey Price, Fang and Wallner \cite{epfw}, which Ghosh Dastidar and Wallner \cite{gdw} applied to a walk with the steps used here, read backwards. Explicit functions built from the Airy function satisfy the recurrence up to a small error, and small changes turn them into upper and lower solutions. Our recurrence has three parameters. Two correction terms, in which the Airy function and its derivative are multiplied by polynomials in the scaled variables, remove the dependence on the third parameter up to the order that is needed.

\paragraph{Conventions.}
The letter $C$ denotes constants $\ge1$ that may change from one occurrence to the next. If they depend on parameters, this is said. ``For $T$ large'' means for all $T\ge T_0$, where $T_0$ depends only on the parameters named. We write $\Ai^2$ for the square of $\Ai$, and $\langle g,h\rangle=\int_0^\infty gh\,dx$.

\paragraph{Arrival weights.}
Let $\pi_T(s)$, for a state $s$ of level $T$, be the sum over all paths of the walk from $(1;0,1)$ that arrive at $s$ by the insertion that leads to level $T$, of the probability of the path times its weights. Put $\pi_1=1$ at $(1;0,1)$. The letter $\pi$ without a subscript is the number $\pi$. Only finitely many $\pi_T(s)$ are nonzero, $\sum_s\pi_T(s)\le1$, and
\begin{equation}\label{split}
 H_n(1;0,1)=\sum_s\pi_T(s)H_n(s)\qquad(1\le T\le n+1).
\end{equation}

\begin{lemma}\label{arrival}
Let $1\le T'\le T''$, and let $\varphi$ be a function on the states with $T'\le T\le T''$. If $\T\varphi\le\varphi$ for $T'\le T<T''$, $v\ge1$, and $\varphi\ge0$ at $v=0$, then $\sum_s\pi_{T''}(s)\varphi(s)\le\sum_s\pi_{T'}(s)\varphi(s)$. If $\T\varphi\ge\varphi$ for these states and $\varphi\le0$ at $v=0$, the opposite inequality holds.
\end{lemma}

\begin{proof}
Let $\psi$ be the solution of $\T\psi=\psi$ that vanishes at $v=0$ and equals $\varphi$ at the states of level $T''$ with $v\ge1$. Then $\sum_s\pi_{T''}(s)\varphi(s)=\sum_s\pi_{T'}(s)\psi(s)$ as in \eqref{split}, since $v\ge1$ at every state with $\pi_{T''}(s)>0$. By Lemma~\ref{comparison} we have $\psi\le\varphi$ in the first case and $\psi\ge\varphi$ in the second.
\end{proof}

\paragraph{The walk without weights.}
In the walk without weights $v$ alone is a random walk with steps $-1$ and $+2$ of mean $0$. Let $h(r,v)$ be the probability that, started with $v$, it makes exactly $r$ insertions before it stops. By the ballot theorem
\begin{equation}\label{hrv}
 h(r,v)=\frac{v}{v+3r}\binom{v+3r}{r}\Bigl(\frac13\Bigr)^r\Bigl(\frac23\Bigr)^{v+2r}\qquad(v\ge1).
\end{equation}
Since $(\frac23)^v$ is the probability that the next $v$ steps are closings, $H_n(T;j,p)$ is the expectation of the product of the weights of the first $r=n+1-T$ insertions, taken over the event that exactly $r$ insertions occur. In particular
\begin{equation}\label{Hh}
 0\le H_n(T;j,p)\le h(n+1-T,\,j+p)\qquad(j+p\ge1).
\end{equation}

\paragraph{The test function.}
Throughout this section and the next let
\[
 \eps=\eps_T=(12T)^{-1/3},\quad x=\eps v,\quad y=\eps j,\quad z=\eps p=x-y,\quad E=E_T(j,p)=e^{-jp/(4T)} .
\]
Then $\frac1T=12\eps^3$, $jp/(4T)=3\eps yz$, and
\begin{equation}\label{Ebound}
 e^{-x^{3/2}/3}\le E_T(j,p)\le1 .
\end{equation}
Indeed $jp\le v^2/4$ and $v\le2T$ give $\frac{jp}{4T}\le\frac{v^{3/2}(2T)^{1/2}}{16T}=\frac{\sqrt{24}}{16}x^{3/2}<\frac13x^{3/2}$, as $v^{3/2}=(12T)^{1/2}x^{3/2}$.

Let $a$ be a zero of $\Ai$ and $f(x)=\Ai(x+a)$, so that $f''=(x+a)f$ and $f(0)=0$. Put
\begin{gather}
 q_T=T^{-1/12}e^{-KaT^{1/3}},\nonumber\\
 G_T(j,p)=f(x)+\eps\,Q_1f(x)-\tfrac12\eps^2yz\bigl[(5ax+9(y^2+yz+z^2))f(x)+18f'(x)\bigr],\label{F}\\
 Q_1=\tfrac32(y^2+z^2)+\tfrac56ax .\nonumber
\end{gather}
The function $G_T$ is symmetric in $j$ and $p$, hence $G_T(j,0)=G_T(0,j)$, and $G_T(0,0)=0$. We write $q\varphi$ for the function $q_T\varphi(T;j,p)$.

\begin{lemma}\label{test}
There is a constant $C_1\ge1$, depending on $a$, such that for $T$ large (depending on $a$) and all states with $v\ge1$
\begin{enumerate}
\item[(a)] $\bigl|q_T^{-1}\T(qG)-G_T\bigr|\le C_1\eps^4E$;
\item[(b)] $|G_T(j,p)-f(x)|\le C_1\eps E$, $|G_{T+1}(j+1,p+1)-f(x)|\le C_1\eps E$ and $|G_T(j,p)|\le C_1e^{-x^{3/2}/2}$;
\item[(c)] if $a=a_1$, then $G_T(j,p)\ge-C_1\eps^2E$.
\end{enumerate}
\end{lemma}

\begin{proof}
\textbf{The step in the variables $\eps,x,y$.} The function $G_T(j,p)$ is $\mathbf G(\eps,x,y)$ for a function $\mathbf G$ defined by \eqref{F} for all real $\eps,x,y$. A closing replaces $(x,y)$ by $(x-\eps,y)$. An insertion replaces $\eps$ by $\lambda\eps$ and $(x,y)$ by $(x',y')=(\lambda(x+2\eps),\lambda(y+\eps))$, where
\[
 \lambda=\eps_{T+1}/\eps_T=(1+12\eps^3)^{-1/3}=1-4\eps^3+O(\eps^6).
\]
Its weight is $1-\frac{j+1}{2T}=1-6\eps^2(y+\eps)$. As $KT^{1/3}=\frac{3}{4\eps}$,
\[
 \mu(\eps):=\frac{q_{T+1}}{q_T}=(1+12\eps^3)^{-1/12}\exp\Bigl(-\frac{3a}{4\eps}\bigl((1+12\eps^3)^{1/3}-1\bigr)\Bigr)=1-3a\eps^2-\eps^3+O(\eps^4),
\]
and $\mu$ extends to a smooth function of $\eps\ge0$. So $q_T^{-1}\T(qG)-G_T=\mathcal R(\eps,x,y)$ with
\begin{equation}\label{G}
 \mathcal R=\tfrac23\mathbf G(\eps,x-\eps,y)+\tfrac13\bigl(1-6\eps^2(y+\eps)\bigr)\mu(\eps)\,\mathbf G(\lambda\eps,x',y')-\mathbf G(\eps,x,y).
\end{equation}

\textbf{The remainder.} We regard $\mathcal R$ as a function of $\eps\in[0,\eps_0]$ for fixed $0\le y\le x$ and expand it at $\eps=0$. Suppose that the terms of orders $\eps^0,\dots,\eps^3$ vanish. Then $|\mathcal R|\le\frac{\eps^4}{24}\sup|\partial_\eps^4\mathcal R|$, and $\partial_\eps^4\mathcal R$ is a finite sum of products of a bounded function of $\eps$, a monomial in $x$ and $y$, and a derivative $f^{(i)}(\xi)$ with $\xi\in\{x-\eps,x',x\}$. If $\eps_0$ is small, all these $\xi$ are at least $\frac{24}{25}x-1$. For such $\xi$ and all $i,m\ge0$,
\begin{equation}\label{decay}
 (1+x)^m\,|f^{(i)}(\xi)|\le C\,e^{-x^{3/2}/2},\qquad C=C(i,m,a),
\end{equation}
because $f^{(i)}$ is a combination of $f$ and $f'$ with polynomial coefficients, $|\Ai(\xi)|+|\Ai'(\xi)|\le C(1+\xi)^{1/4}e^{-\frac23\xi^{3/2}}$ for $\xi\ge0$, and $\frac23(\frac{24}{25})^{3/2}>0.62$. The shifts by $a$ and by $-1$ change the exponent $\frac23(\frac{24}{25}x)^{3/2}$ by at most $C(1+\sqrt x)$, and $0.62\,x^{3/2}-C(1+\sqrt x)-\frac12x^{3/2}$ is bounded below. Where $\xi+a<0$, the variable $x$ is bounded and \eqref{decay} is trivial. By \eqref{Ebound} we have $e^{-x^{3/2}/2}\le E$, and (a) follows. The three bounds in (b) follow in the same way from \eqref{decay} and an expansion to order $\eps^0$.

\textbf{The orders $\eps^0$ to $\eps^3$.} Write $\mathbf G=f+\eps Q_1f+\eps^2g$, where $g$ is the last term of \eqref{F} divided by $\eps^2$. For smooth $\varphi(x,y)$
\[
 \tfrac23\varphi(x-\eps,y)+\tfrac13\varphi(x+2\eps,y+\eps)-\varphi=\tfrac\eps3\varphi_y+\eps^2\mathcal D\varphi+O(\eps^3),\qquad
 \mathcal D=\partial_x^2+\tfrac23\partial_x\partial_y+\tfrac16\partial_y^2,
\]
and for $\varphi=f(x)$ the term of order $\eps^3$ is $\frac13f'''$. The orders $\eps^0$ and $\eps^1$ of $\mathcal R$ vanish since $f$ does not depend on $y$. At order $\eps^2$ we have to show
\begin{equation}\label{order2}
 \tfrac13\partial_y(Q_1f)+f''-(2y+a)f=0 .
\end{equation}
Since $Q_1=\frac32x^2-3xy+3y^2+\frac56ax$, we have $\frac13\partial_yQ_1=2y-x$, and \eqref{order2} is $f''=(x+a)f$. At order $\eps^3$, collecting also the products of the terms $-6\eps^2y-3a\eps^2$ and $2\eps f'$, the term $-4\eps^3x$ of $x'$ and the terms $-6\eps^3-\eps^3$ of the weight and of $\mu$, we have to show
\begin{equation}\label{order3}
 \tfrac13\partial_yg+(\mathcal D-2y-a)(Q_1f)+\tfrac13f'''-(2a+4y+\tfrac43x)f'-\tfrac73f=0 .
\end{equation}
The derivatives of $Q_1$ are $\partial_xQ_1=3x-3y+\frac56a$, $\partial_x^2Q_1=3$, $\partial_yQ_1=6y-3x$, $\partial_x\partial_yQ_1=-3$ and $\partial_y^2Q_1=6$. Hence
\[
 \mathcal D(Q_1f)=Q_1(x+a)f+(4x-2y+\tfrac53a)f'+2f .
\]
With $f'''=f+(x+a)f'$ the terms of \eqref{order3} other than $\frac13\partial_yg$ add up to
\[
 (x-2y)Q_1f+\bigl(2+\tfrac13-\tfrac73\bigr)f+\bigl(4x-2y+\tfrac53a+\tfrac13x+\tfrac13a-2a-4y-\tfrac43x\bigr)f'=(x-2y)(Q_1f+3f').
\]
On the other hand $\partial_y(yz)=x-2y$ and $Q_1=\frac32x^2+\frac56ax-3yz$, as $z=x-y$. Since $y^2+yz+z^2=x^2-yz$, we have $g=-3\bigl[(\frac32x^2+\frac56ax)yz-\frac32(yz)^2\bigr]f-9yzf'$ and $\frac13\partial_yg=-(x-2y)(Q_1f+3f')$. This proves \eqref{order3}.

\textbf{Part (c).} For $a=a_1$ we have $f\ge0$ on $x\ge0$. Moreover $Q_1\ge\frac34x^2-1.95x>-1.3$, so $1+\eps Q_1>0$ for $\eps\le\frac12$. Hence $G_T\ge-\eps^2|g|$, and $|g|\le CE$ by \eqref{decay}.
\end{proof}

The factor $T^{-1/12}$ in $q_T$ and the term $\frac56ax$ in $Q_1$ are forced: the average of \eqref{order3} over $0\le y\le x$ no longer contains $g$, and it is an equation for these two quantities.

\paragraph{The slack function.}
From here to the end of this section let $a=a_1$, $f(x)=\Ai(x+a_1)$, and let $q_T$, $G_T$ be the functions above for this $a$. Put
\[
 w(x)=8-7e^{-x},\qquad W_T(j,p)=w(x)\,E_T(j,p).
\]
So $1\le w\le8$, $w$ is increasing, and $E\le W\le8E$.

\begin{lemma}\label{slack}
There is a constant $C_2\ge1$ such that for $T$ large and all states with $v\ge1$
\[
 q_T^{-1}\T(qW)-W_T\ \le\ \eps^2E\Bigl(C_2f(x)-\frac{1+x}{25}\Bigr).
\]
\end{lemma}

\begin{proof}
\textbf{Step 1.} We claim that $w''-(x+a_1)w\le C_2f-(1+x)$ on $x\ge0$ for some $C_2$. Put $\alpha=-a_1\in(2.33,2.34)$. We have to bound
\[
 \Xi(x)=-7e^{-x}+(\alpha-x)(8-7e^{-x})+1+x .
\]
For $x\ge\alpha+1$ we have $8-7e^{-x}>7$ and $\Xi\le-7(x-\alpha)+1+x=-6(x-\alpha)+1+\alpha<0$. For $x\le\frac1{10}$ we have $7e^{-x}\ge6.3$ and $8-7e^{-x}\le1+7x\le1.7$, so $\Xi\le-6.3+2.34\cdot1.7+1.1<0$. On $[\frac1{10},\alpha+1]$ the function $f$ has a positive minimum and $\Xi$ is bounded.

\textbf{Step 2: $x\le\eps^{-1/4}$.} Under a closing the exponent $jp/(4T)$ of $E$ decreases by $j/(4T)=3\eps^2y$. Under an insertion it increases by
\begin{equation}\label{Delta}
 \Delta=\frac{(j+1)(p+1)}{4(T+1)}-\frac{jp}{4T}=\frac{1}{4(T+1)}\Bigl(j+p+1-\frac{jp}T\Bigr)=3\eps^2x+O(\eps^3(1+x)^2).
\end{equation}
As in the proof of Lemma~\ref{test} put $x'=\eps_{T+1}(v+2)$ and $\mu=q_{T+1}/q_T$. Then $x'=x+2\eps+O(\eps^3(1+x))$ and $\mu=1-3a\eps^2+O(\eps^3)$. The derivatives of $w$ are bounded. Hence $q_T^{-1}\T(qW)/E$ equals
\begin{align*}
 &\tfrac23(1+3\eps^2y)\bigl(w-\eps w'+\tfrac12\eps^2w''\bigr)
 +\tfrac13(1-6\eps^2y-3\eps^2x-3a\eps^2)\bigl(w+2\eps w'+2\eps^2w''\bigr)\\
 &\quad+O(\eps^3(1+x)^2)=w+\eps^2\bigl(w''-(x+a)w\bigr)+O(\eps^3(1+x)^2).
\end{align*}
By Step 1 the difference $q_T^{-1}\T(qW)/E-w$ is at most $\eps^2\bigl(C_2f-(1+x)+C\eps(1+x)^2\bigr)$. Since $\eps(1+x)\le2\eps^{3/4}$ this gives the claim for $T$ large.

\textbf{Step 3: $x>\eps^{-1/4}$.} Put $u=j/T$ and $u'=p/T$. Both lie in $[0,1]$. We claim that
\[
 \gamma(u,u'):=\tfrac23e^{u/4}+\tfrac13\bigl(1-\tfrac u2\bigr)e^{-(u+u'-uu')/4}\le1-\frac{u+u'}{150}\qquad(0\le u,u'\le1).
\]
For fixed $u$ the left side is convex in $u'$, so it suffices to consider $u'=0$ and $u'=1$. The second derivative of $(1-\frac u2)e^{-u/4}$ is $(\frac5{16}-\frac u{32})e^{-u/4}>0$. So $\gamma(u,0)$ and $\gamma(u,1)$ are convex in $u$, and it suffices to check the four corners. There $\gamma(0,0)=1$, $\gamma(0,1)=\frac23+\frac13e^{-1/4}<0.93$ and $\gamma(1,0)=\gamma(1,1)=\frac23e^{1/4}+\frac16e^{-1/4}<0.986<1-\frac2{150}$.

By \eqref{Delta}, $\Delta=\frac{T}{4(T+1)}(u+u'-uu'+\frac1T)\ge\frac14(u+u'-uu')-\frac{u+u'}{4T}$. Also $e^{(u+u')/(4T)}\le1+\frac{u+u'}T$, $1-\frac{j+1}{2T}\le1-\frac u2$, $\mu\le1+8\eps^2$ for $T$ large, $w(x-\eps)\le w(x)$ and $w(x')\le8\le(1+7e^{-x})w(x)$. Therefore, as $u+u'=v/T=12\eps^2x$,
\[
 \frac{q_T^{-1}\T(qW)}{E\,w(x)}\le\gamma(u,u')+\tfrac13\Bigl[(1+8\eps^2)(1+7e^{-x})\Bigl(1+\frac{u+u'}T\Bigr)-1\Bigr]
 \le1-0.08\,\eps^2x+C\bigl(\eps^2+e^{-x}+\eps^5x\bigr).
\]
For $x>\eps^{-1/4}$ and $T$ large the right side is at most $1-0.06\,\eps^2x\le1-\eps^2\frac{1+x}{25}$. Since $w\ge1$ and $f\ge0$ this implies the claim.
\end{proof}

\paragraph{Upper and lower solutions.}
Let $C_1$ be the constant of Lemma~\ref{test} for $a=a_1$ and $C_2$ that of Lemma~\ref{slack}. For $B\ge200C_1$ put
\[
 \tau=12C_2B,\qquad \eta_{\max}(B)=\frac1{5400\,\tau} .
\]
For $0\le\eta\le\eta_{\max}(B)$ and an integer $T_1$ define for $T\le T_1$
\begin{gather*}
 \eta_T=\eta\exp\Bigl(-\frac{\eps_{T_1}^2(T_1-T)}{900}\Bigr),\qquad \delta_T=B\eps_T^2+\eta_T,\\
 \theta_T=\tau\eps_T^2(\eps_T^2+\eta_T),\qquad \omega_T=\exp\Bigl(-\sum_{i=T}^{T_1-1}\theta_i\Bigr),\\
 Z^+=q_T\,\omega_T^{-1}\bigl(G_T+\delta_TW_T\bigr),\qquad Z^-=q_T\,\omega_T\bigl(G_T-\delta_TW_T\bigr).
\end{gather*}

\begin{lemma}\label{families}
For every $B\ge200C_1$ there is $T_0(B)$ such that for all $0\le\eta\le\eta_{\max}(B)$, all $T_1>T\ge T_0(B)$ and all states of level $T$ with $v\ge1$
\[
 \T Z^+\le Z^+-\frac B{200}\,\eps_T^4\,q_T\omega_T^{-1}E_T,\qquad \T Z^-\ge Z^- .
\]
Moreover $Z^+\ge0$ for $T_0(B)\le T\le T_1$, and with an absolute constant $C$
\begin{equation}\label{mbound}
 0\le-\log \omega_T\le\tau\sum_{i\ge T}\eps_i^4+C\tau\eta .
\end{equation}
\end{lemma}

\begin{proof}
Let $T$ be large, depending on $B$. For a function $\varphi$ put
\[
 I[\varphi]=\tfrac13\Bigl(1-\frac{j+1}{2T}\Bigr)\frac{q_{T+1}}{q_T}\,\varphi(T+1;j+1,p+1),
\]
the contribution of the insertion to $q_T^{-1}\T(q\varphi)$. Its coefficient lies in $[\frac16,1]$, because $q_{T+1}/q_T=1+3|a_1|\eps^2+O(\eps^3)$ lies in $[1,2]$. By Lemma~\ref{test}(b) and Lemma~\ref{slack}
\[
 I[G]\ge\tfrac16f(x)-C_1\eps E,\qquad 0\le I[W]\le q_T^{-1}\T(qW)\le W+C_2\eps^2fE\le9E .
\]
Since $\eps_T$ decreases and $\eps_{T_1}\le\eps_T$, we have $\delta_{T+1}\le e^{\eps_{T_1}^2/900}\delta_T\le(1+\frac{\eps^2}{450})\delta_T$. Finally $\eps^2+\eta_T\le\delta_T\le B(\eps^2+\eta_T)$.

\textbf{The function $Z^+$.} Put $\chi=1-e^{-\theta_T}$, so $\frac12\theta_T\le\chi\le\theta_T$. Then
\begin{align*}
 \frac{\T Z^+-Z^+}{q_T\omega_T^{-1}}
 ={}&\bigl[q_T^{-1}\T(qG)-G\bigr]-\chi I[G]+\delta_T\bigl[q_T^{-1}\T(qW)-W\bigr]+\bigl((1-\chi)\delta_{T+1}-\delta_T\bigr)I[W]\\
 \le{}&C_1\eps^4E-\tfrac1{12}\theta_Tf+C_1\eps\theta_TE+\delta_T\eps^2E\Bigl(C_2f-\frac{1}{25}\Bigr)+\frac{\eps^2}{450}\delta_T\cdot9E .
\end{align*}
Since $\frac1{12}\theta_T=C_2B\eps^2(\eps^2+\eta_T)\ge C_2\eps^2\delta_T$ and $0\le E\le1$, the terms with $f$ add up to at most $0$. For $T$ large, $\tau C_1\eps\le\frac1{400}$, so $C_1\eps\theta_T\le\frac1{400}\eps^2\delta_T$. Hence the right side is at most
\[
 \eps^2E\Bigl[C_1\eps^2+\delta_T\Bigl(\frac1{400}-\frac1{25}+\frac1{50}\Bigr)\Bigr]\le\eps^2E\Bigl[\frac B{200}\eps^2-\frac{\delta_T}{100}\Bigr]\le-\frac B{200}\eps^4E .
\]

\textbf{The function $Z^-$.} Put $\chi'=e^{\theta_T}-1$, so $\theta_T\le\chi'\le2\theta_T$. Then
\begin{align*}
 \frac{\T Z^--Z^-}{q_T\omega_T}
 ={}&\bigl[q_T^{-1}\T(qG)-G\bigr]+\chi' I[G]-\delta_T\bigl[q_T^{-1}\T(qW)-W\bigr]-\bigl((1+\chi')\delta_{T+1}-\delta_T\bigr)I[W]\\
 \ge{}&-C_1\eps^4E+\tfrac16\theta_Tf-2C_1\eps\theta_TE-\delta_T\eps^2E\Bigl(C_2f-\frac{1}{25}\Bigr)-\Bigl(3\theta_T+\frac{\eps^2}{450}\Bigr)\delta_T\cdot9E .
\end{align*}
Here we used $(1+2\theta_T)(1+\frac{\eps^2}{450})-1\le3\theta_T+\frac{\eps^2}{450}$. Again the terms with $f$ add up to at least $0$. For $T$ large, $27\theta_T\le27\tau\eps^2(\eps^2+\eta_{\max}(B))\le\frac{\eps^2}{100}$ by the choice of $\eta_{\max}(B)$, and $2C_1\eps\theta_T\le\frac1{200}\eps^2\delta_T$. So the right side is at least
\[
 \eps^2E\Bigl[-C_1\eps^2+\delta_T\Bigl(\frac1{25}-\frac1{50}-\frac1{100}-\frac1{200}\Bigr)\Bigr]\ge\eps^2E\Bigl[\frac{\delta_T}{200}-C_1\eps^2\Bigr]\ge0,
\]
as $\delta_T\ge B\eps^2\ge200C_1\eps^2$.

\textbf{The remaining claims.} By Lemma~\ref{test}(c), $G_T+\delta_TW_T\ge(B-C_1)\eps^2E\ge0$, also at $v=0$, where $G_T=0$. For \eqref{mbound} we have to bound $\sum_{i<T_1}\eps_i^2\eta_i$. For $i\ge T_1/2$ we have $\eps_i^2\le2\eps_{T_1}^2$, and these terms contribute at most $2\eta\sum_{k\ge1}\eps_{T_1}^2e^{-k\eps_{T_1}^2/900}\le1800\,\eta$. For $i<T_1/2$ we have $\eta_i\le\eta\exp(-\eps_{T_1}^2T_1/1800)\le\eta\exp(-T_1^{1/3}/10800)$, as $\eps_{T_1}^2T_1=12^{-2/3}T_1^{1/3}\ge\frac16T_1^{1/3}$, while $\sum_{i<T_1}\eps_i^2\le T_1^{1/3}$. So these terms contribute at most $C\eta$.
\end{proof}

\paragraph{The last insertions.}
The next lemma describes $H_n$ at a level from which only about $n^{2/3}$ insertions remain.

\begin{lemma}\label{last}
Let $r\ge0$ and $v\ge1$.
\begin{enumerate}
\item[(a)] For $r\ge1$ we have $h(r,v)\le\dfrac v{6r^{3/2}}\exp\Bigl(-\dfrac{2v^2}{9(v+3r)}\Bigr)$. Consequently, with $\zeta=v^2/r$,
\[
 h(r,v)\le v^{-2}\zeta^{3/2}e^{-\zeta/27}\quad\text{if }3r\ge v,\qquad h(r,v)\le v\,e^{-v/9}\quad\text{if }3r<v .
\]
\item[(b)] If $r\ge1$ and $(T;j,p)$ is a state with $j+p=v$ and $v+3r\le\frac52T$, then
\[
 h(r,v)\le\frac v{6r^{3/2}}\exp\Bigl(-\frac{v^2}{16(v+3r)}\Bigr)E_T(j,p).
\]
\item[(c)] For every $X\ge1$ there is $c>0$ such that for all $n\ge n_0(X)$, with $r=\lceil n^{2/3}\rceil$, we have $H_n(n+1-r;j,p)\ge c\,v\,r^{-3/2}$ for all states of level $n+1-r$ with $1\le v\le X\sqrt r$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Let $t=v+3r$ be the number of steps and $g_r=\binom tr3^{-r}(2/3)^{t-r}$, so $h(r,v)=\frac vtg_r$ by \eqref{hrv}. Stirling's formula in Robbins' form, $k!=\sqrt{2\pi k}\,k^ke^{-k}e^{\rho_k}$ with $\frac1{12k+1}<\rho_k<\frac1{12k}$, gives
\begin{equation}\label{stirling}
 e^{-1/6}\le g_r\Big/\Bigl(\sqrt{\frac{t}{2\pi r(t-r)}}\;e^{-tJ}\Bigr)\le1,\qquad J=\frac rt\log\frac{3r}t+\frac{t-r}t\log\frac{3(t-r)}{2t} .
\end{equation}
$J$ is the relative entropy of the Bernoulli laws with parameters $\frac rt$ and $\frac13$, whose difference is $\frac13-\frac rt=\frac v{3t}$. So $tJ\ge2t(\frac v{3t})^2=\frac{2v^2}{9t}$ by Pinsker's inequality. Since $t-r\ge\frac23t$, the square root is at most $\sqrt{3/(4\pi r)}<\frac1{2\sqrt r}$. With $\frac vt\le\frac v{3r}$ the first bound follows. If $3r\ge v$, then $v+3r\le6r$ and $r^{-3/2}=v^{-3}\zeta^{3/2}$. If $1\le3r<v$, then $v+3r<2v$. For $r=0$ we have $h=(\frac23)^v<e^{-v/9}$.

(b) By \eqref{Ebound} and its proof, $E_T(j,p)\ge e^{-v^2/(16T)}\ge\exp\bigl(-\frac{5v^2}{32(v+3r)}\bigr)$, and $\frac29-\frac5{32}=\frac{19}{288}>\frac1{16}$.

(c) First, $h(r,v)\ge c_Xvr^{-3/2}$ for $r\ge1$ and $1\le v\le X\sqrt r$ with some $c_X>0$. This follows from \eqref{stirling}, since $tJ$ is at most $t$ times the $\chi^2$-distance $\frac92(\frac v{3t})^2$, that is $tJ\le\frac{v^2}{2t}\le\frac{X^2}6$, and $t\le(X+3)r$.

Let $T_1=n+1-r$, and let $Y\ge\max(7,X+1)$ be such that $e^{-Y^2/27}\le\frac12c_X$. Consider the walk without weights from the given state, the event $\mathcal A$ that it makes exactly $r$ insertions, and the event $\mathcal B$ that $v<Y\sqrt r$ up to and including the $r$th insertion. If $\mathcal A$ occurs but $\mathcal B$ does not, consider the first time at which $v\ge Y\sqrt r$. This is after an insertion. The value $v'$ at this time satisfies $Y\sqrt r\le v'<Y\sqrt r+2$, and exactly $r'$ further insertions follow for some $0\le r'<r$. As $v$ is a nonnegative martingale until it is stopped, such a time exists with probability at most $v/(Y\sqrt r)$. By (a), if $3r'\ge v'$ then $h(r',v')\le v'^{-2}\zeta^{3/2}e^{-\zeta/27}$ with $\zeta=v'^2/r'\ge Y^2\ge49$. This function of $\zeta$ is decreasing for $\zeta\ge40.5$, so $h(r',v')\le\frac{Y}{r}e^{-Y^2/27}$. If $3r'<v'$ the same bound holds for $r$ large, since $h(r',v')\le v'e^{-v'/9}$. By the strong Markov property
\[
 \Pro(\mathcal A\setminus\mathcal B)\le\frac v{Y\sqrt r}\cdot\frac Yre^{-Y^2/27}\le\tfrac12c_Xvr^{-3/2},\qquad \Pro(\mathcal A\cap\mathcal B)\ge\tfrac12c_Xvr^{-3/2}.
\]
On $\mathcal A\cap\mathcal B$ the weight of each of the $r$ insertions is at least $1-\frac{Y\sqrt r+1}{2T_1}\ge1-\frac{Y\sqrt r}{T_1}\ge e^{-2Y\sqrt r/T_1}$ for $n$ large, and $r^{3/2}/T_1\le6$. So the product of the weights is at least $e^{-12Y}$, and $H_n\ge\frac12e^{-12Y}c_Xvr^{-3/2}$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{theta}]
Fix $B=200C_1$ and $\eta=\eta_{\max}(B)$, and let $T_0\ge T_0(B)$ be a fixed level, which will be chosen below. Let $n$ be large, $r=\lceil n^{2/3}\rceil$ and $T_1=n+1-r$. All constants in this proof are independent of $n$. By \eqref{mbound}, $1/C\le \omega_{T_0}\le1$. Note that $\omega_{T_1}=1$, and that $\eps_{T_1}\sqrt r\to12^{-1/3}$.

\textbf{Upper bound.} At level $T_1$ we have $G+\delta_{T_1}W\ge f-C_1\eps_{T_1}E+\eta E\ge\frac\eta2E$ for $n$ large. Since $v\le2T_1$ and $3r\le\frac12T_1$ for $n$ large, Lemma~\ref{last}(b) applies. If $v\le3r$ it gives $r\,h(r,v)\le\frac v{\sqrt r}e^{-v^2/(96r)}E\le CE$, and if $v>3r$ it gives $r\,h(r,v)\le ve^{-v/32}E\le CE$. With \eqref{Hh}
\[
 H_n\le\frac CrE_{T_1}\le\frac Cr\,q_{T_1}^{-1}Z^+\qquad\text{at level }T_1 .
\]
At $v=0$ we have $H_n=0\le Z^+$. By Lemmas~\ref{families} and~\ref{comparison} we have $H_n\le\frac Crq_{T_1}^{-1}Z^+$ at level $T_0$. There are finitely many states of level $T_0$, and $Z^+$ is bounded there uniformly in $n$. So \eqref{split} gives $H_n(1;0,1)\le\frac Crq_{T_1}^{-1}$.

\textbf{Lower bound.} At level $T_1$, for $n$ large, we have by Lemma~\ref{test}(b), \eqref{decay} and \eqref{Ebound}
\[
 q_{T_1}^{-1}Z^-\le f(x)+C_1\eps_{T_1}E-\eta E\le f(x)-\tfrac\eta2E\le\min(Cx,\,Ce^{-x^{3/2}/2})-\tfrac\eta2e^{-x^{3/2}/3} .
\]
So there are $0<c'<X'$, depending only on $\eta$, such that $Z^->0$ at level $T_1$ only if $c'\le x\le X'$. In this range $v/\sqrt r$ lies between positive constants, so $H_n\ge c/r$ by Lemma~\ref{last}(c), while $Z^-\le Cq_{T_1}$. Hence $H_n\ge\frac crq_{T_1}^{-1}Z^-$ at level $T_1$ for some $c>0$. At $v=0$ we have $Z^-<0\le H_n$. By Lemmas~\ref{families} and~\ref{comparison} we have $H_n\ge\frac crq_{T_1}^{-1}Z^-$ at level $T_0$.

It remains to find a state $s_0$ of level $T_0$ with $\pi_{T_0}(s_0)>0$ and $Z^-(s_0)\ge1/C$. For $k\ge1$ and $T_0>k$ the state $(T_0;k,k+1)$ is reached from $(1;0,1)$: an insertion followed by two closings leads from $(T;0,1)$ to $(T+1;1,0)=(T+1;0,1)$, and $k$ insertions lead from $(T_0-k;0,1)$ to $(T_0;k,k+1)$. Choose $k$ with $x=(2k+1)\eps_{T_0}\in[1,2]$, which is possible with $k<T_0$ if $T_0$ is large. Then
\[
 G_{T_0}-\delta_{T_0}W_{T_0}\ge\min_{[1,2]}f-C_1\eps_{T_0}-8\bigl(B\eps_{T_0}^2+\eta_{T_0}\bigr)\ge\tfrac12\min_{[1,2]}f>0
\]
if $T_0$ is chosen large enough and then $n$ is large, because $\eta_{T_0}\to0$ as $T_1\to\infty$. Let $s_0$ be this state. By \eqref{split}, $H_n(1;0,1)\ge \pi_{T_0}(s_0)H_n(s_0)\ge\frac crq_{T_1}^{-1}$ with a new $c>0$.

\textbf{Conclusion.} We have $n^{1/3}-T_1^{1/3}=O(rn^{-2/3})=O(1)$. So
\[
 \frac1rq_{T_1}^{-1}=\frac1r\,T_1^{1/12}e^{Ka_1T_1^{1/3}}
\]
lies between constant multiples of $n^{-2/3+1/12}e^{Ka_1n^{1/3}}=n^{-7/12}e^{Ka_1n^{1/3}}$. With Lemma~\ref{walk} this proves the proposition for $n$ large. For the remaining $n$ it holds after a change of the constants, since $A_n(1)>0$.
\end{proof}

\sect{The asymptotic formula}\label{sec:equiv}

This section refines the argument of Section~\ref{sec:theta} and proves Theorem~\ref{airythm}(i). We follow the walk back from a level with about $\frac13\sigma(12n)^{2/3}$ insertions left, for a small parameter $\sigma$, and expand the values there in Airy functions.

\paragraph{Notation.}
For $k\ge1$ let $f_k(x)=\Ai(x+a_k)$, and let $q^{(k)}_T$, $G^{(k)}_T$ be the functions of Section~\ref{sec:theta} for $a=a_k$. We keep $f=f_1$, $q=q^{(1)}$, $G=G^{(1)}$, and $w$, $W_T$, $\delta_T$, $\omega_T$ and $Z^\pm$ have the same meaning as in Section~\ref{sec:theta}. Put $Z^{(k)}_T=q^{(k)}_TG^{(k)}_T$. Let $C_1$, $C_2$ be the constants of Section~\ref{sec:theta} for $a_1$ and $C_1(a_k)$ the constant of Lemma~\ref{test} for $a=a_k$, and put $B_0=200C_1$, $\eta_*=\eta_{\max}(B_0)$. The numbers $B_0$ and $\eta_*$ are absolute constants, and $C$ now denotes absolute constants unless a dependence is stated. We write $Z^+_{B,\eta;T_1}$ for the function $Z^+$ with the given parameters. Symbols such as $n(\sigma)$, $n(\sigma,\rho)$, $X(\sigma,\rho)$ and $T(\sigma,\rho)$ denote thresholds that depend only on the parameters shown and may change from one occurrence to the next. For $T\ge1$ let
\begin{equation}\label{MN}
 M_T=\sum_s\pi_T(s)\,q_TG_T(s),\qquad \overline M_T=\sum_s\pi_T(s)\,q_TW_T(s).
\end{equation}

\begin{proposition}\label{equiv}
There is a constant $\kappa_A>0$ with $A_n(1)\sim\kappa_A\,27^nn!\,e^{Ka_1n^{1/3}}n^{-7/12}$ as $n\to\infty$. Moreover
$\kappa_A=\frac92\,12^{-2/3}M_\infty/\Ai'(a_1)$, where $M_\infty$ is the limit of the finite sums $M_T$ in \eqref{MN}.
\end{proposition}

\begin{proof}
\textbf{Step 1.} \emph{For $T$ large, $\frac1C\le M_T\le C$ and $\overline M_T\le C$.} Let $T_0$ and $s_0$ be as in the proof of Proposition~\ref{theta} and apply Lemma~\ref{families} with $B_0$, $\eta_*$ on the levels from $T_0$ to $T_1:=T$. Since $Z^+\ge0$, Lemma~\ref{arrival} gives
\[
 \sum_s\pi_T(s)\,q_T(G_T+\delta_TW_T)(s)\le\sum_s\pi_{T_0}(s)Z^+(s)\le C .
\]
Here $\delta_T\ge\eta_*$ and $G_T\ge-C_1\eps_T^2W_T$, so $\overline M_T\le C$, and $M_T\le C$ since $W\ge0$. The function $\max(Z^-,0)$ vanishes at $v=0$ and satisfies $\T\max(Z^-,0)\ge\max(Z^-,0)$, because the coefficients of $\T$ are positive. So Lemma~\ref{arrival} gives
\[
 \sum_s\pi_T(s)\,q_T\max(G_T-\delta_TW_T,0)(s)\ge \pi_{T_0}(s_0)Z^-(s_0)\ge\frac1C .
\]
The left side is at most $M_T+C_1\eps_T^2\overline M_T$, and the lower bound for $M_T$ follows.

\textbf{Step 2: the last $r$ insertions.} Fix $\sigma\in(0,1]$ and put
\[
 \ell=(12n)^{1/3},\qquad r=\lceil\tfrac13\sigma \ell^2\rceil,\qquad T_\sigma=n+1-r,\qquad k_\sigma(x)=\frac{3}{2\sqrt\pi}\,\sigma^{-3/2}x\,e^{-x^2/(4\sigma)} .
\]
At level $T_\sigma$ the variable is $x=\eps_{T_\sigma}v$, and $\eps_{T_\sigma}\ell\to1$ as $n\to\infty$. We claim that for $n\ge n(\sigma)$ and all states of level $T_\sigma$ with $v\ge1$
\begin{equation}\label{claimA}
 h(r,v)-C\sigma\bigl(h(r,v)+\ell^{-2}W\bigr)\le H_n\le h(r,v),
\end{equation}
and that for every $\rho\in(0,1)$ and $n\ge n(\sigma,\rho)$
\begin{equation}\label{claimB}
 \bigl|\ell^2h(r,v)-k_\sigma(x)\bigr|\le\rho E .
\end{equation}

\emph{Large $v$.} For $n$ large Lemma~\ref{last}(b) applies at level $T_\sigma$. With $\zeta=v^2/r$ it gives
\begin{equation}\label{tailh}
 \ell^2h(r,v)\le\frac{\ell^2}r\sqrt\zeta\,e^{-\zeta/96}E\quad(v\le3r),\qquad \ell^2h(r,v)\le \ell^2v\,e^{-v/32}E\quad(v>3r).
\end{equation}

\emph{Proof of \eqref{claimA}.} The upper bound is \eqref{Hh}. Let $n$ be so large that $r\le\frac12\sigma \ell^2$. If $v>\ell$, then $\zeta\ge \ell^2/r\ge2/\sigma$, and \eqref{tailh} yields $\ell^2h\le\zeta^{3/2}e^{-\zeta/96}E\le C\zeta^{-1}E\le C\sigma W$ if $v\le3r$. For $v>3r$ it yields $\ell^2h\le v^3e^{-v/32}E\le\sigma W$ for $n\ge n(\sigma)$. As $H_n\ge0$, the claim holds. Let $v\le \ell$. Consider the walk without weights and the event $\mathcal A$ of exactly $r$ insertions, and let $\mathcal B$ be the event that $v<2\ell$ up to and including the $r$th insertion. On $\mathcal A\cap\mathcal B$ the product of the weights is at least $1-r\frac{2\ell+1}{2T_\sigma}\ge1-5\sigma$ for $n\ge n(\sigma)$, because $r\ell/T_\sigma\to4\sigma$. As in the proof of Lemma~\ref{last}(c), $\Pro(\mathcal A\setminus\mathcal B)$ is at most the maximum of $h(r',v')$ over $0\le r'<r$ and $2\ell\le v'<2\ell+2$. By Lemma~\ref{last}(a) this is at most $\ell^{-2}\zeta^{3/2}e^{-\zeta/27}\le C\ell^{-2}\zeta^{-1}\le C\sigma \ell^{-2}$ if $3r'\ge v'$, where now $\zeta=v'^2/r'\ge4\ell^2/r\ge8/\sigma$. If $3r'<v'$ it is at most $v'e^{-v'/9}\le\sigma \ell^{-2}$ for $n\ge n(\sigma)$. Hence $H_n\ge(1-5\sigma)h-C\sigma \ell^{-2}$ if $5\sigma\le1$, and $W\ge E\ge e^{-\ell^2/(16T_\sigma)}\ge\frac12$. If $5\sigma>1$, then \eqref{claimA} is trivial for $C\ge5$.

\emph{Proof of \eqref{claimB}.} For $x\ge X$, with $X=X(\sigma,\rho)$ large and $n\ge n(\sigma,\rho)$, \eqref{tailh} gives $\ell^2h\le\frac\rho2E$. Moreover $E\ge\exp\bigl(-\frac{v^2}{16T_\sigma}\bigr)$, where $\frac{v^2}{16T_\sigma}=\frac{x^2}{16T_\sigma\eps_{T_\sigma}^2}\le\frac{x^2}{8\sigma}$ for $n$ large, since $T\eps_T^2\to\infty$. So also $k_\sigma(x)\le\frac\rho2E$ for $x\ge X$ and $X$ large. For $x\le X$ we have $v=O(\sqrt r)$. In \eqref{stirling}, where $t=v+3r$, the middle term is now $1+O(1/r)$ and $J=\frac94(\frac v{3t})^2+O\bigl((\frac vt)^3\bigr)$. So $tJ=\frac{v^2}{12r}+o(1)$, and
\[
 h(r,v)=\frac{v}{3r}\sqrt{\frac{3}{4\pi r}}\;e^{-v^2/(12r)}\,(1+o(1))=\frac{v}{2\sqrt{3\pi}\,r^{3/2}}\,e^{-v^2/(12r)}\,(1+o(1))
\]
uniformly for $x\le X$. Since $r/\ell^2\to\sigma/3$ and $v/\ell-x\to0$ uniformly, this gives $\ell^2h(r,v)-k_\sigma(x)\to0$. Also $E\to1$ uniformly for $x\le X$. This proves \eqref{claimB}.

\textbf{Step 3: expansion in Airy functions.} The operator $\mathcal L=-\frac{d^2}{dx^2}+x$ on $(0,\infty)$ with the boundary condition $g(0)=0$ is self-adjoint with compact resolvent, and its eigenfunctions are the $f_k$, with $\mathcal Lf_k=-a_kf_k$; see \cite{titch}, or \cite[Theorem~XIII.67]{rs} applied to $-\frac{d^2}{dx^2}+|x|$ and odd functions on the line. So the $f_k$ form an orthogonal basis of $L^2(0,\infty)$. Let
\[
 c_k=c_k(\sigma)=\frac{\langle k_\sigma,f_k\rangle}{\langle f_k,f_k\rangle},\qquad g_\nu=k_\sigma-\sum_{k=1}^\nu c_kf_k .
\]
The odd function $k_\sigma$ is smooth, rapidly decreasing and vanishes at $0$. So $\langle\mathcal Lk_\sigma,f_k\rangle=-a_k\langle k_\sigma,f_k\rangle$, and both $g_\nu$ and $\mathcal Lg_\nu$ tend to $0$ in $L^2(0,\infty)$. Integration by parts gives $\|g_\nu'\|^2\le\langle\mathcal Lg_\nu,g_\nu\rangle$ and $g_\nu(x)^2\le2\|g_\nu\|\,\|g_\nu'\|$. So $g_\nu\to0$ uniformly on $[0,\infty)$. Given $\rho$, fix $\nu=\nu(\sigma,\rho)$ with $|g_\nu|\le\rho$. Then for $n\ge n(\sigma,\rho)$ and all states of level $T_\sigma$ with $v\ge1$
\begin{equation}\label{start}
 \Bigl|\ell^2h(r,v)-\sum_{k=1}^\nu c_kG^{(k)}_{T_\sigma}(j,p)\Bigr|\le5\rho E .
\end{equation}
Indeed for $x\le X$ we have $E\ge\frac12$ for $n$ large, and by \eqref{claimB} and Lemma~\ref{test}(b) the left side is at most $\rho E+\rho+\sum_{k\le\nu}|c_k|C_1(a_k)\eps_{T_\sigma}\le\rho E+2\rho$. For $x>X$ and $X=X(\sigma,\rho)$ large, $k_\sigma(x)\le\rho E$ as in Step 2, and $|G^{(k)}|\le C_1(a_k)e^{-x^{3/2}/2}\le C_1(a_k)e^{-x^{3/2}/6}E$ by \eqref{Ebound}.

We also need $c_1(\sigma)$. From $(x\Ai^2-\Ai'^2)'=\Ai^2$ we get $\langle f,f\rangle=\Ai'(a_1)^2$. Substituting $x=\sqrt\sigma\,t$,
\[
 \langle k_\sigma,f\rangle=\frac3{2\sqrt\pi}\int_0^\infty t\,e^{-t^2/4}\,\frac{f(\sqrt\sigma\,t)}{\sqrt\sigma}\,dt\ \longrightarrow\ \frac{3f'(0)}{2\sqrt\pi}\int_0^\infty t^2e^{-t^2/4}\,dt=3\Ai'(a_1)\qquad(\sigma\to0),
\]
by dominated convergence, since $|f(x)|\le Cx$. So $|c_1(\sigma)|\le C$ for $\sigma\in(0,1]$ and $c_1(\sigma)\to3/\Ai'(a_1)$ as $\sigma\to0$.

\textbf{Step 4: going down to a fixed level.} For $T\le T_\sigma$ let $\hat H$ and $\hat W$ be the solutions of $\T\varphi=\varphi$ $(T<T_\sigma$, $v\ge1)$ that vanish at $v=0$ and equal $\ell^2h(r,v)$ and $W_{T_\sigma}$, respectively, at the states of level $T_\sigma$ with $v\ge1$. By \eqref{claimA} and Lemma~\ref{comparison}
\begin{equation}\label{HH}
 -C\sigma(\hat H+\hat W)\le \ell^2H_n-\hat H\le0 .
\end{equation}
Consider the error
\[
 \mathcal E=\hat H-\sum_{k=1}^\nu c_k\,Z^{(k)}_T/q^{(k)}_{T_\sigma}\qquad(T\le T_\sigma).
\]
It vanishes at $v=0$, and $|\mathcal E|\le5\rho E$ at level $T_\sigma$ by \eqref{start}. Since $a_k\le a_1$, we have $q^{(k)}_T/q^{(k)}_{T_\sigma}\le q_T/q_{T_\sigma}$ for $T\le T_\sigma$. By Lemma~\ref{test}(a)
\[
 |\T\mathcal E-\mathcal E|\le C_*\,\eps_T^4\,E_T\,\frac{q_T}{q_{T_\sigma}}\quad\text{for }T\ge T(\sigma,\rho),\ v\ge1,\qquad C_*=C_*(\sigma,\rho)=\sum_{k=1}^\nu|c_k|\,C_1(a_k).
\]
Let $B\ge B_0$ and
\[
 \mathcal U=\frac1{q_{T_\sigma}}\Bigl(\frac{10\rho}{\eta_*}\,Z^+_{B_0,\eta_*;T_\sigma}+\frac{200\,C_*}{B}\,Z^+_{B,0;T_\sigma}\Bigr).
\]
By Lemma~\ref{families}, and since $\omega_T^{-1}\ge1$, we have $\T\,\mathcal U\le\mathcal U-C_*\eps_T^4E_Tq_T/q_{T_\sigma}$ for $T(B)\le T<T_\sigma$, where $T(B)=\max(T_0(B_0),T_0(B))$. At level $T_\sigma$ we have $Z^+_{B_0,\eta_*;T_\sigma}/q_{T_\sigma}\ge(\eta_*-C_1\eps_{T_\sigma}^2)W\ge\frac{\eta_*}2W$ for $n$ large, and the second term is nonnegative, so $\mathcal U\ge5\rho E\ge|\mathcal E|$. Lemma~\ref{comparison}, applied to $\mathcal U\pm\mathcal E$ and $0$, gives $|\mathcal E|\le\mathcal U$ for all levels $T$ with $\max(T(B),T(\sigma,\rho))\le T\le T_\sigma$. In the same way $\hat W\le\frac2{\eta_*q_{T_\sigma}}Z^+_{B_0,\eta_*;T_\sigma}$ for $T_0(B_0)\le T\le T_\sigma$.

\textbf{Step 5: conclusion.} Let $\sigma\in(0,1]$, $\rho\in(0,1)$ and $B\ge\max(B_0,C_*(\sigma,\rho))$. Let $T$ be a level with $T\ge T^*(\sigma,\rho,B)$, where $T^*$ is so large that the bounds of Step 4 hold at level $T$, the bounds of Step 1 hold, and $12C_2B\sum_{i\ge T^*}\eps_i^4\le1$ and $B\eps_{T^*}^2\le1$. Keep $T$ fixed and let $n\to\infty$. By \eqref{mbound} and Step 1
\[
 \sum_s\pi_T(s)\,Z^+(s)=\omega_T^{-1}\sum_s\pi_T(s)\,q_T(G_T+\delta_TW_T)(s)\le C
\]
for both functions $Z^+$ in $\mathcal U$. So
\[
 \Bigl|q_{T_\sigma}\sum_s\pi_T(s)\hat H(s)-c_1M_T-\sum_{k=2}^\nu c_k\frac{q_{T_\sigma}}{q^{(k)}_{T_\sigma}}\sum_s\pi_T(s)Z^{(k)}_T(s)\Bigr|\le C\Bigl(\rho+\frac{C_*}B\Bigr).
\]
For $2\le k\le\nu$ we have $q_{T_\sigma}/q^{(k)}_{T_\sigma}=\exp(-K(a_1-a_k)T_\sigma^{1/3})\to0$ as $n\to\infty$. In particular the numbers $q_{T_\sigma}\sum_s\pi_T(s)\hat H(s)$ are at most $C$ for $n$ large, and the same holds for $\hat W$ in place of $\hat H$. With \eqref{HH} and \eqref{split} we obtain
\begin{equation}\label{final}
 \limsup_{n\to\infty}\bigl|q_{T_\sigma}\ell^2H_n(1;0,1)-c_1(\sigma)M_T\bigr|\le C\Bigl(\sigma+\rho+\frac{C_*(\sigma,\rho)}B\Bigr)\qquad(T\ge T^*(\sigma,\rho,B)).
\end{equation}
Put
\begin{equation}\label{kappan}
 \kappa_n=\frac{A_n(1)}{27^nn!\,e^{Ka_1n^{1/3}}n^{-7/12}}=\tfrac32\,n^{7/12}e^{-Ka_1n^{1/3}}H_n(1;0,1),
\end{equation}
where the second expression is Lemma~\ref{walk}. By Proposition~\ref{theta} this sequence lies between two positive constants. Since $T_\sigma^{1/3}=n^{1/3}-\frac{12^{2/3}}9\sigma+o(1)$ and $K\frac{12^{2/3}}9=1$, we have $q_{T_\sigma}\ell^2=12^{2/3}n^{7/12}e^{-Ka_1n^{1/3}+a_1\sigma}(1+o(1))$. So \eqref{final} holds with $\frac23\,12^{2/3}e^{a_1\sigma}\kappa_n$ in place of $q_{T_\sigma}\ell^2H_n(1;0,1)$. Therefore
\[
 \limsup_n\kappa_n-\liminf_n\kappa_n\le C\Bigl(\sigma+\rho+\frac{C_*(\sigma,\rho)}B\Bigr).
\]
Let first $B\to\infty$, then $\rho\to0$, then $\sigma\to0$. It follows that $\kappa_n$ converges to a limit $\kappa_A$, and $\kappa_A>0$. Now \eqref{final} says that $|\frac23\,12^{2/3}e^{a_1\sigma}\kappa_A-c_1(\sigma)M_T|$ is at most its right side for $T\ge T^*(\sigma,\rho,B)$. The same order of limits and $c_1(\sigma)\to3/\Ai'(a_1)$ show that $M_T$ converges to $M_\infty=\frac29\,12^{2/3}\Ai'(a_1)\,\kappa_A$. This is the formula for $\kappa_A$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{airythm}, parts (i) and (iii)]
Part (i) is Proposition~\ref{equiv}. It gives $\log A_n(1)=\log(27^nn!)+Ka_1n^{1/3}+O(\log n)$ as $n\to\infty$. By part (ii), which was proved in Section~\ref{sec:words}, $\log F_{2n+1}$ and $\log L_n$ differ from $\log A_n(1)$ by $O(\log n)$. This proves part (iii).
\end{proof}

\begin{proof}[Proof of Corollary~\ref{unknot}]
By Lemma~\ref{unknotlemma} the probability is at least $F_N/N!$. The equality follows from Theorem~\ref{airythm}(iii) and Stirling's formula, which gives $n!/(2n+1)!=n^{-n}(e/4)^ne^{O(\log n)}$. The last bound is Theorem~\ref{stretched}.
\end{proof}

\sect{The constant, numerical evidence and the literature}\label{sec:constant}

\paragraph{Where the constant comes from.}
The following heuristic explains the value of the constant. It is not used in the proofs. The width $v=j+p$ of the walk in Section~\ref{sec:walk} makes steps $-1$ and $+2$ with variance $2$ per step, and after $T-1$ insertions about $t=3T$ steps have been made. A step loses the factor $1-\frac{j+1}{2T}$ with probability $\frac13$, that is, about $j/(6T)$ on average. The average of $j$ over a stage is about $v/2$. This is the content of \eqref{order2}, where $Q_1$ replaces $2y$ by its average $x$. So the average loss per step is about $v/(12T)=v/(4t)$. A walk with variance $\sigma^2$ per step that is kept positive and loses the fraction $a(t)v$ in step $t$ decays per step like $\exp\bigl(-|a_1|(\sigma^2/2)^{1/3}a(t)^{2/3}\bigr)$: the exponent is minus the lowest eigenvalue of $-\frac{\sigma^2}2\frac{d^2}{d\zeta^2}+a(t)\zeta$ on $\zeta\ge0$ with zero boundary value. See \cite{flajlou} for the Airy function in area problems. With $\sigma^2=2$ and $a(t)=\frac1{4t}$, integration over $0<t\le3n$ gives
\[
 |a_1|\int_0^{3n}\frac{dt}{(4t)^{2/3}}=3|a_1|\Bigl(\frac{3n}{16}\Bigr)^{1/3}=K|a_1|\,n^{1/3} .
\]
The power of $n$ is $-\frac7{12}=-\frac23+\frac1{12}$. The first term comes from the last insertions, about $n^{2/3}$ in number, after which the walk has to stop at the right time. The second one comes from the factor $T^{-1/12}$ in $q_T$.

\paragraph{Numerical values for the matched words.}
Table~\ref{tab:kappa} shows the quotient $\kappa_n$ of \eqref{kappan}. For $n\le1\,600$ it was computed from the exact integers $U_n$ of \eqref{urec}, and for larger $n$ from the recursion of the walk in floating point arithmetic. For $1\le n\le1\,600$ the two methods agree to a relative error below $10^{-12}$.
\begin{table}[t]
\centering
\small
\begin{tabular}{lccccccc}
\toprule
$n$ & $10$ & $100$ & $400$ & $800$ & $1\,600$ & $3\,000$ & $6\,000$\\
\midrule
$\kappa_n$ & $4.33179$ & $3.70168$ & $3.48277$ & $3.40663$ & $3.34666$ & $3.30334$ & $3.26524$\\
\bottomrule
\end{tabular}
\caption{The quotient $\kappa_n=A_n(1)/\bigl(27^nn!\,e^{Ka_1n^{1/3}}n^{-7/12}\bigr)$, which tends to $\kappa_A$.}
\label{tab:kappa}
\end{table}
Extrapolation of $\kappa_n$ in powers of $n^{-1/3}$ gives $\kappa_A\approx3.1209$. Independently, extrapolation of the sums $M_T$ of \eqref{MN} in powers of $T^{-1/3}$ gives $\frac92\,12^{-2/3}M_\infty/\Ai'(a_1)\approx3.1209$. These decimal values are not proved.

\paragraph{Numerical values for the cancellable permutations.}
For $F_N$ only the numerical evidence for Conjecture~\ref{airyconj} is available. We computed $F_N$ exactly from \eqref{cycliccount} for $N\le1\,001$ and fitted
\[
 \log\frac{F_{2n+1}}{27^nn!}\quad\text{to}\quad-cn^{1/3}+\gamma\log n+d_0+\sum_{i=1}^{3}d_in^{-i/3}
\]
by least squares over $250\le n\le500$. The result is $c=4.0153$ and $\gamma=0.861$. By Theorem~\ref{airythm} the value of $c$ is $K|a_1|=4.014697\ldots$. With this $c$ fixed the fit gives $\gamma=0.855$ and $e^{d_0}=0.690$. With this $c$ and two to five correction terms in place of three, $\gamma$ stays between $0.849$ and $0.856$ and $e^{d_0}$ between $0.68$ and $0.74$. This suggests $\gamma_F\approx0.85$ and $\kappa_F\approx0.7$. The value $\gamma_F=\frac56$ is not excluded.
We have no recurrence for $L_n$. Table~\ref{tab:first} gives its values for $n\le6$.

\paragraph{Relation to the literature.}
Elvey Price, Fang and Wallner proved that the number of compacted binary trees is $\Theta\bigl(n!\,4^ne^{3a_1n^{1/3}}n^{3/4}\bigr)$ \cite{epfw} and that the number of minimal
deterministic automata with $n+1$ states recognizing a finite binary language is $\Theta\bigl(n!\,8^ne^{3a_1n^{1/3}}n^{7/8}\bigr)$ \cite{epfw2}. Their proofs
construct explicit upper and lower solutions of a two-parameter recurrence. The constant in front of $n^{1/3}$ depends on the class.
Fuchs, Yu and Zhang \cite{fyz} proved by this method that the number of tree-child networks with $n$ leaves is
$\Theta\bigl(n^{-2/3}e^{a_1(3n)^{1/3}}(12/e^2)^nn^{2n}\bigr)$, and two recent papers, written independently of each other, find the leading constant. Pons Viver \cite[Theorem~4.1]{pons} gives it with three correction terms, by a saddle point analysis of an exact integral, and Maci\'a and Stufler \cite[Theorem~1.1]{macstu} give a full asymptotic expansion, by products of matrices that converge to an Airy semigroup.
The method also gives $\Theta\bigl(n!\,12^ne^{a_1(3n)^{1/3}}n^{-2/3}\bigr)$ for certain Young tableaux with periodic walls \cite{bw}, and for $d$-combining tree-child networks an exponent $3a_1\bigl(\frac{d-1}{d+1}\bigr)^{2/3}n^{1/3}$ for every $d\ge2$ \cite{cflwy}. A stretched exponential of another kind occurs for the pairs of permutations of $n$ entries that avoid the two patterns $(12,12)$ and $(231,312)$. Their number is asymptotic to $c\,n!\,e^{\sqrt{12n}}n^{5/12}$ with a constant $c>0$ \cite[Section~1 and Theorem~1]{epst}.
For linear recurrences in two parameters whose weights depend on only one of them, Elvey Price, Fang, Louf and Wallner \cite[Theorem~21]{epflw} give conditions under which a guessed asymptotic formula is correct. The weights in \eqref{op} are of a different kind.

The closest result is that of Ghosh Dastidar and Wallner \cite{gdw}, who extended the method of \cite{epfw} to relaxed $k$-ary trees and to walks with steps $1$ and $-(k-1)$. For $k=3$ they obtain $\Theta\bigl((n!)^2(27/4)^ne^{3\cdot3^{1/3}a_1n^{1/3}}n^{5/3}\bigr)$. Up to reversal this is a walk with the same steps $-1$ and $+2$ as ours, and its area penalty is to leading order four times as strong. This accounts for the factor $4^{-2/3}=16^{-1/3}$ between their constant $3\cdot3^{1/3}a_1$ and our constant $3(3/16)^{1/3}a_1$.

The value of the constant is also the one predicted by known results on random walks with an area penalty. For a centered random walk with variance $\sigma^2$ per step that is kept positive and weighted by $\exp(-\sum_ta(t)v_t)$ with a slowly varying weight $a(t)$, Mallein \cite[Theorem~2.1]{mallein} proved an exponent of the form $2^{-1/3}a_1\int(\sigma a(t))^{2/3}\,dt$ with an error $o(n^{1/3})$. For $\sigma^2=2$ and $a(t)=\frac1{4t}$ on $(0,3n]$ the integral gives $Ka_1n^{1/3}$, as in the heuristic above. The weight $\frac1{4t}$ is singular at $t=0$ and the penalty in \eqref{op} is not exactly an area, so the theorem does not apply directly. See also \cite{isv} for walks with a constant penalty and \cite[Appendix~A]{mz} for the corresponding parabolic equation with a time-dependent coefficient.

\sect{Numerical tables and finite checks}\label{sec:tables}
\paragraph{The bounds in numbers.}
Table~\ref{tab:logs} lists $\log\bigl(X/(27^nn!)\bigr)$ for the bounds and counts $X$. The exact values of $A_n(1)$ and $F_N$ come from \eqref{urec} and \eqref{cycliccount}. The last column is the main term of Theorem~\ref{airythm}(iii).
\begin{table}[t]
\centering
\small
\begin{tabular}{rrrrrrrr}
\toprule
 & \multicolumn{3}{c}{upper bounds for $F_N$} & \multicolumn{2}{c}{exact values} & lower bound for $F_N$ & main term\\
$n$ & Thm.~\ref{rate} & $N^2A_n(1)$ & Thm.~\ref{stretched} & $A_n(1)$ & $F_N$ & Thm.~\ref{stretched} & $Ka_1n^{1/3}$\\
\midrule
$16$ & $1.4$ & $-3.3$ & $9.1$ & $-10.30$ & $-7.55$ & $-89$ & $-10.1$\\
$32$ & $1.7$ & $-5.0$ & $9.1$ & $-13.39$ & $-9.77$ & $-109$ & $-12.7$\\
$64$ & $2.1$ & $-7.4$ & $8.8$ & $-17.15$ & $-12.59$ & $-133$ & $-16.1$\\
$120$ & $2.4$ & $-10.3$ & $8.2$ & $-21.30$ & $-15.87$ & $-159$ & $-19.8$\\
$200$ & $2.6$ & $-13.3$ & $7.4$ & $-25.29$ & $-19.14$ & $-183$ & $-23.5$\\
$400$ & $3.0$ & $-18.5$ & $5.7$ & $-31.83$ & $-24.70$ & $-221$ & $-29.6$\\
$1\,000$ & $3.4$ & $-27.8$ & $2.3$ & $-42.96$ & -- & $-284$ & $-40.1$\\
$10^4$ & $4.6$ & -- & $-16.2$ & -- & -- & $-540$ & $-86.5$\\
$10^5$ & $5.7$ & -- & $-61.3$ & -- & -- & $-1\,063$ & $-186.3$\\
$10^6$ & $6.9$ & -- & $-163.9$ & -- & -- & $-2\,160$ & $-401.5$\\
\bottomrule
\end{tabular}
\caption{The values $\log\bigl(X/(27^nn!)\bigr)$ for the bounds and counts $X$, rounded to the nearest value.}
\label{tab:logs}
\end{table}
A dash means that the exact value is not computed by the programs listed below. At $n=10^4$ the upper bound of Theorem~\ref{stretched} is smaller than that of Theorem~\ref{rate} by a factor of more than $e^{20}$, and at $n=10^6$ by a factor of more than $e^{170}$.
The column $N^2A_n(1)$ needs only the recurrence \eqref{urec}. It is smaller than the bound of Theorem~\ref{rate} by a factor of more than $e^{31}$ at $n=1\,000$. The two explicit constants $20$ and $2$ in Theorem~\ref{stretched} are far from the true value $K|a_1|=4.0146\ldots$ of Theorem~\ref{airythm}.

\paragraph{Finite checks.}
The proofs do not use the following computations. They were made as checks.
\begin{itemize}
\item Theorem~\ref{recurrence}: the recurrence agrees with exhaustive reduction through eleven petals. Of the $10!$ words with the largest height last, $1\,626\,946$ reduce, which gives $17\,896\,406$ permutations. At thirteen petals a separate enumeration, which uses the first-choice property and keeps the original height labels, found $143\,995\,750$ reducible words among all $12!$ words with the largest height last, confirming $F_{13}=1\,871\,944\,750$.
\item Lemma~\ref{stages}: matched words with at most four pairs were enumerated together with their stages.
\item Lemma~\ref{bijections}: direct enumeration and insertion of layers both gave $2$, $16$, $404$, $16\,238$ elements of $\mathcal C$ with $n=1,2,3,4$ pairs. The swaps in the proof and the recovery of their inputs were checked on $3\,560$ sampled orders with $12$ to $100$ blocks.
\item Lemmas~\ref{layers} and~\ref{stageexact} and Proposition~\ref{explicit}: for $n\le40$ the totals $A_n(1)$ from \eqref{layerrec} were compared with the stage sum \eqref{stagesum}, the upper bound was checked and the identity \eqref{secondcount} was tested.
\end{itemize}
Five programs are archived together with their recorded outputs \cite{archive}. The enumeration at thirteen petals, the value $L_6$ and the test of the swaps on sampled orders are not part of them.
\begin{itemize}
\item \texttt{check\_numbers.py} recomputes the first values, with exhaustive enumeration of $F_N$ for $N\le11$ and of $L_n$ for $n\le5$. It enumerates the matched words with $n\le4$ pairs and compares them with \eqref{stagesum} term by term, repeats the comparison for $n\le40$ in the list above, and recomputes the decimal constants and the thresholds printed in the text.
\item \texttt{explicit\_bounds.py} tests Section~\ref{sec:walk}: the identities behind (P2), \eqref{lossV} and \eqref{onestage} by computer algebra, the inequality $\T\psi\ge\psi$ and \eqref{onestage} on finite ranges, and Lemma~\ref{walk} for small $n$ in rational arithmetic.
\item \texttt{airy\_expansion.py} derives the exponent $\frac1{12}$ of $T$ in $q_T$, the function $Q_1$ and the last term of \eqref{F} by computer algebra for a symbolic $a$, and verifies that the orders $\eps^0$ to $\eps^3$ of \eqref{G} vanish identically.
\item \texttt{airy\_exact.py} computes Table~\ref{tab:kappa} and the two extrapolations of $\kappa_A$.
\item \texttt{petal\_values.py} computes $F_N$ for $N\le1\,001$, Table~\ref{tab:logs} and the fits for $F_N$ in Section~\ref{sec:constant}.
\end{itemize}

\sect{Formal verification}\label{sec:lean}

\paragraph{The statements in Lean.}
The assertions in Table~\ref{tab:lean} are proved in a Lean~4 project \cite{archive}. None of these theorems has a hypothesis other than the ones stated in the table and in the text below. The combined theorem \texttt{Theorem26.cancel} covers Theorems~\ref{recurrence} and~\ref{rate} and the first inequality of Corollary~\ref{unknot} for the regular star. The number in its name does not refer to the present paper. Appendix~\ref{app:lean} quotes the main statements and gives the verification commands.
\begin{table}[!ht]
\centering
\footnotesize
\begin{tabular}{ll}
\toprule
Statement & Lean name\\
\midrule
Definition of the count $F_N$ & \texttt{PetalCyclic.F}\\
The limit $27$ & \texttt{PetalGrowth.growth}\\
$F_N\le N\,4^nn!\binom{3n}n\le N\,27^nn!$ for every $n\ge0$ & \texttt{Theorem26.bounds}\\
The recurrence \eqref{cycliccount} for odd $N\ge3$ & \texttt{PetalRecurrence.cycliccount}\\
The term $t=N$ of \eqref{cycliccount} is $F_N$ & \texttt{PetalRecurrence.last}, \texttt{rational\_term}\\
$F_N$ for the seven odd $N\le13$ & \texttt{PetalValues.values}\\
Combined statement with the unknot lower bound & \texttt{Theorem26.cancel}\\
The inequalities \eqref{cutbounds} & \texttt{PetalCyclic.cut\_bounds}\\
\midrule
Theorem~\ref{airythm}(ii) with the stage sum for $A_n(1)$ & \texttt{StretchAlt.counts\_agree}\\
The recurrence \eqref{urec} for $2^{-n}$ times the stage sum & \texttt{StretchAlt.stage\_recurrence}\\
Theorem~\ref{stretched}, lower bound for the stage sum & \texttt{StretchLower.stageCount\_lower\_explicit}\\
Theorem~\ref{stretched}, upper bound for the stage sum & \texttt{StretchUpper.stageCount\_two}\\
Theorem~\ref{stretched}, bounds for $F_N$ & \texttt{Stretched.count}\\
The limit \eqref{leanlimit} for $F_{2n+1}$ & \texttt{Stretched.airy\_limit}, \texttt{stretched\_exponential}\\
The same limit for the stage sum & \texttt{Stretched.airy\_limit\_stageCount}\\
The same limit for $L_n$ & \texttt{Stretched.airy\_limit\_words}\\
A solution $A$ with largest zero $a$ exists & \texttt{Stretched.exists\_airy}\\
The zero $a$ does not depend on $A$ & \texttt{Stretched.airy\_unique}\\
$A$ is unique up to a positive factor & \texttt{Stretched.airy\_proportional}, \texttt{isAiry\_iff}\\
$-2.33811<a<-2.3381$ & \texttt{Stretched.airy\_zero\_bounds}\\
\bottomrule
\end{tabular}
\caption{The statements proved in Lean.}
\label{tab:lean}
\end{table}

The formal count uses labeled permutations. Survivors keep their labels. In each cyclic order one of the two open arcs between the entries to be deleted must contain no survivor. This agrees with Section~\ref{sec:intro} since reranking preserves both cyclic orders.

\paragraph{The explicit bounds and the limit.}
In Lean \texttt{stageCount 0 1 n} is the stage sum on the right side of \eqref{stagesum} for $n\ge1$, and $1$ for $n=0$. The bounds of Theorem~\ref{stretched} are proved for every $n\ge0$ as in Section~\ref{sec:walk}, with the same test functions. In the lower bound for $F_N$ the theorem \texttt{Stretched.count} has the factor $N^{1-l}$ with $l=6\log2/\log\frac32=10.257\ldots$ in place of $N^{-11}$, which is slightly better.

Mathlib has no Airy function. Other Lean libraries have one, among them \href{https://github.com/TauCetiProject/TauCeti}{Tau Ceti}, which also has a theorem that polygons related by triangle moves are ambient isotopic. The project uses Mathlib only. It works with a solution $A$ of $A''=xA$ that vanishes at a point $a$ and is positive and bounded to the right of $a$. It proves that such a pair exists, that $a$ does not depend on the solution, and that $A$ is unique up to a positive factor. It is a standard fact that $\Ai$ and $a_1$ form such a pair, so $a=a_1$. The theorem \texttt{Stretched.airy\_limit} states that for every such pair
\begin{equation}\label{leanlimit}
 \lim_{n\to\infty}\frac1{n^{1/3}}\log\frac{F_{2n+1}}{27^nn!}=Ka ,
\end{equation}
and \texttt{Stretched.stretched\_exponential} combines this with the existence of the pair and the bounds for $a$. The Lean proof splits the stages into the single steps of Section~\ref{sec:walk} and compares the stage sum with functions built from $A$. It uses coarser upper and lower solutions than Section~\ref{sec:theta}, one for each rate a little smaller or a little larger than $|a|$, on a scale that depends on the number of steps made instead of the level. So it gives the limit \eqref{leanlimit} without an error term.

\paragraph{The unknot event.}
For $n>0$ take $N=2n+1$ equally spaced tips on a circle, numbered counterclockwise. Traverse them in steps of $n+1$ modulo $N$, so that the angle of the tip grows by $\pi+\pi/N$ at each step. Draw each chord at the height given by the corresponding entry of the permutation and join successive chords by a vertical segment at their common tip. This is the star presentation of a petal diagram \cite[Fig.~4]{ehln}. The figure there is traversed in the opposite sense. This gives the mirror image of the knot, and the unknot event is the same. The identification with the single-crossing picture is not part of the Lean proof. It is given on paper in Appendix~\ref{app:lean}.

Lean realizes this star in a chart of the unit three-sphere. For $N=1$ it uses the reference great circle. In the namespace \texttt{PetalAmbient.CyclicTips}, \texttt{regular\_embedding} proves that the image is an embedded circle and \texttt{regular\_unknot} takes every cancellable word to the ambient unknot event. This means that a family of homeomorphisms of the whole sphere starts at the identity and carries the image onto the great circle at time one. The maps and their inverses are jointly continuous in time and space. These are separate theorems, and only the resulting probability bound is part of \texttt{Theorem26.cancel}. Counting these words gives the first inequality in Corollary~\ref{unknot} for this presentation. No converse is assumed.

\paragraph{Scope.}
The following is proved on paper only: the equality of the stage sum with the number $A_n(1)$ of matched words (Lemma~\ref{stageexact}), which the Lean results for $F_N$ and $L_n$ do not need; the error term $O(\log n)$ in Theorem~\ref{airythm}(iii); the power $n^{-7/12}$ and the constant $\kappa_A$ in Theorem~\ref{airythm}(i); the identification of the petal diagram with the star; the asymptotic form and the final bound in Corollary~\ref{unknot}; and the last statement of Lemma~\ref{cutting} with the remark on linear adjacency after it. Conjecture~\ref{airyconj} is not proved.

\sect{Origin and use of AI}\label{sec:origin}

The question is due to Even-Zohar, Hass, Linial and Nowik \cite{pp2018,slides}. AI systems generated the text, the proofs and the programs, and Mohan Kolli directed the work. The results were first written as part of a longer manuscript on another subject.
Claude (Anthropic) supplied the value $27$ before the layer argument was developed, and the alternating nesting argument used here for the finite upper bound of Theorem~\ref{rate}.
OpenAI Codex developed the remaining arguments for Theorems~\ref{recurrence} and~\ref{rate} and for the first inequality of Corollary~\ref{unknot}, wrote and revised their text, searched the literature, implemented the checks of these results and developed their Lean proofs.

Theorems~\ref{airythm} and~\ref{stretched} were added in further rounds of AI work. Claude developed the comparison of words with matched words, the explicit bounds, the proof of the Airy constant and of the asymptotic formula, and the Lean proofs of the explicit bounds and of the limit. It also proposed Conjecture~\ref{airyconj}, which is not proved.
Literature searches by AI found the earlier work cited in Section~\ref{sec:constant} and included the search of the data files of the On-Line Encyclopedia of Integer Sequences. Claude put the present paper together from the longer manuscript and the later proofs, and wrote the introduction, the section on formal verification and the connecting sentences. No specialist has read the paper.

\clearpage
\appendix
\sect{The Lean statements and how to check them}\label{app:lean}

The combined statement in the file \texttt{Theorem26.lean} reads as follows. In Lean the series $\Phi$ and $\Psi$ are called $U$ and $V$, not to be confused with $U_n$ and with the width $V$ in Section~\ref{sec:walk}. The second conjunct is the probability bound for the star in Section~\ref{sec:lean}. Here \texttt{F} is \texttt{PetalCyclic.F} and \texttt{probability} is the proportion among all $N!$ permutations. The function \texttt{term} in the fifth conjunct is the summand of the recurrence for $t$ without its sign, by the separate theorem \texttt{PetalRecurrence.rational\_term}.

\medskip\noindent
\begin{minipage}{\textwidth}
\footnotesize
\begin{verbatim}
theorem cancel :
    Tendsto (fun n : ℕ => ((F (2*n+1) : ℝ) / n.factorial) ^ ((n:ℝ)⁻¹)) atTop (𝓝 27) ∧
    (∀ n : ℕ, (F (2*n+1) : ℝ) / (2*n+1).factorial ≤
      probability (2*n+1) (fun w => PetalAmbient.AmbientIsotopic
        (PetalAmbient.CyclicTips.regularStar w) PetalAmbient.greatCircle)) ∧
    (∀ n : ℕ, F (2*n+1) ≤ (2*n+1)*4^n*n.factorial*(3*n).choose n ∧
      (2*n+1)*4^n*n.factorial*(3*n).choose n ≤ (2*n+1)*27^n*n.factorial) ∧
    (∀ N : ℕ, 3 ≤ N → Odd N →
      (2:ℚ) * N = ∑ j ∈ range N, let t := j+1
        (-1:ℚ)^(N-t) * ((N:ℚ)^2 / (t:ℚ)^2 * ∑ s ∈ range (t+1), if Odd s then
          (t.choose s : ℚ) * ((t.factorial : ℚ) / s.factorial) * F s *
            ((PowerSeries.coeff N (U^s * V^(t-s)) : ℤ) : ℚ) else 0)) ∧
    (∀ N : ℕ, 3 ≤ N → PetalRecurrence.term F N N = F N) ∧
    F 1 = 1 ∧ F 3 = 6 ∧ F 5 = 110 ∧ F 7 = 3934 ∧ F 9 = 223470 ∧
      F 11 = 17896406 ∧ F 13 = 1871944750 :=
\end{verbatim}
\end{minipage}

\bigskip\noindent
The explicit bounds for $F_N$ in the file \texttt{StretchMain.lean} are the following theorem in the namespace \texttt{Stretched}. The number \texttt{loss} is defined as $6\log2/\log\frac32$.

\medskip\noindent
\begin{minipage}{\textwidth}
\footnotesize
\begin{verbatim}
theorem count (n : ℕ) :
    (2*n+1 : ℝ)^(1 - loss) * (27^n * n.factorial * exp (-20 * (n:ℝ)^((1:ℝ)/3))) ≤ F (2*n+1) ∧
    (F (2*n+1) : ℝ) ≤
      3 * exp 6 * (2*n+1)^2 * 27^n * n.factorial * exp (-2 * (n:ℝ)^((1:ℝ)/3)) :=
\end{verbatim}
\end{minipage}

\bigskip\noindent
The limit in the file \texttt{StretchAiry.lean} is the next theorem in the same namespace. The number \texttt{airyScale} is defined as $3(3/16)^{1/3}$, which is $K$.

\medskip\noindent
\begin{minipage}{\textwidth}
\footnotesize
\begin{verbatim}
theorem stretched_exponential : ∃ (A : ℝ → ℝ) (a : ℝ), IsAiry A a ∧
    -2.33811 < a ∧ a < -2.3381 ∧
    Tendsto (fun n : ℕ => Real.log ((PetalCyclic.F (2*n+1) : ℝ) / (27^n * n.factorial)) /
      (n:ℝ)^((1:ℝ)/3)) atTop (𝓝 (airyScale * a)) :=
\end{verbatim}
\end{minipage}

\bigskip\noindent
Here \texttt{IsAiry} is the following definition in \texttt{StretchAiryDefs.lean}.

\medskip\noindent
\begin{minipage}{\textwidth}
\footnotesize
\begin{verbatim}
structure IsAiry (A : ℝ → ℝ) (a : ℝ) : Prop where
  smooth : ContDiff ℝ 3 A
  equation : ∀ x : ℝ, deriv (deriv A) x = x * A x
  zero : A a = 0
  pos : ∀ x : ℝ, a < x → 0 < A x
  bounded : ∃ C : ℝ, ∀ x : ℝ, a ≤ x → A x ≤ C
\end{verbatim}
\end{minipage}

\bigskip\noindent
The project uses Lean~4.37.1 and Mathlib at the commit
\begin{center}
\small\texttt{58f6e1abecd1dd1ec62c854c5c1d0aa266502bcf}.
\end{center}
The verifier checks $1\,142$ source declarations in $71$ modules. The only axioms admitted are \texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}. With the pinned Lean toolchain and Python~3.11 or newer, run these commands in the folder \texttt{lean} of the archive \cite{archive}.
\begin{center}
\small
\begin{tabular}{l}
\texttt{shasum -a 256 -c verification/SOURCES.sha256}\\
\texttt{lake exe cache get}\\
\texttt{python3 -IB verify.py}
\end{tabular}
\end{center}
Check the supplied hashes first because the verifier rewrites the manifest. The second command obtains the compiled dependencies. The verifier checks the dependency revisions, builds the modules in a fresh directory, replays them with Lean's kernel checker, audits the signatures and axiom dependencies of public and private declarations and runs the linters.

\paragraph{From the petal diagram to the star.}
Let $N=2n+1\ge3$ and suppose that the petals are traversed counterclockwise, as in Figure~\ref{fig:petal}. For the other sense reflect the plane, which does not affect whether the knot is trivial. Isotope the plane so that the strands of the petal diagram are equally spaced diameters of a round disk of radius $\frac12$. Strand $i$ lies at the height given by the $i$th entry of the permutation and ends at angle $\varphi_i=\varphi_0+i(\pi+\pi/N)$, with indices modulo $N$. Petal $i$ joins this end to the beginning of strand $i+1$, which has angle $\varphi_i+\pi/N$. The arcs $[\varphi_i,\varphi_i+\pi/N]$ are disjoint and the petals are not nested. So petal $i$ and the segment joining its ends bound a disk that meets the rest of the knot only in these two ends, and the disks of different petals are disjoint. We replace each petal by its segment. Now rotate the two ends of each connecting segment toward the angle $\varphi_i+\pi/(2N)$, keeping the strands straight and horizontal and the connecting segments straight. Strands stay at different heights, and the projection of each connecting segment cuts off an arc of the circle that contains no other end. Hence the polygon stays embedded, and the motion extends to an ambient isotopy. At the end the connecting segments are vertical and the polygon is the star of Section~\ref{sec:lean}, up to a rotation and a translation. A tame knot is trivial in $\mathbb R^3$ if and only if some ambient isotopy of the three-sphere takes it to a great circle, so the event in Lean is that $\mathcal K$ is the unknot. Not every star satisfies it. For example the star of $1\,3\,5\,2\,4$ is a trefoil. This last remark is not proved in Lean.


\begingroup
\small
\begin{thebibliography}{99}
\raggedright\setlength{\itemsep}{0pt}\setlength{\parsep}{0pt}
\bibitem{adams} C.~Adams, T.~Crawford, B.~DeMeo, M.~Landry, A.~T.~Lin, M.~Montee, S.~Park, S.~Venkatesh and F.~Yhee, \emph{Knot projections with a single multi-crossing}, J. Knot Theory Ramifications \textbf{24} (2015), 1550011, \href{https://arxiv.org/abs/1208.5742}{arXiv:1208.5742}.
\bibitem{bw} C.~Banderier and M.~Wallner, \emph{Young tableaux with periodic walls: counting with the density method}, S\'em. Lothar. Combin. \textbf{85B} (2021), Article~47, 12~pp.
\bibitem{cflwy} Y.-S.~Chang, M.~Fuchs, H.~Liu, M.~Wallner and G.-R.~Yu, \emph{Enumerative and distributional results for $d$-combining tree-child networks}, Adv. in Appl. Math. \textbf{157} (2024), 102704, \href{https://arxiv.org/abs/2209.03850}{arXiv:2209.03850}.
\bibitem{claesson} A.~Claesson, \emph{From Hertzsprung's problem to pattern-rewriting systems}, Algebr. Comb. \textbf{5} (2022), 1257--1277, \href{https://arxiv.org/abs/2012.15309}{arXiv:2012.15309}.
\bibitem{colton} L.~Colton, C.~Glover, M.~Hughes and S.~Sandberg, \emph{A Reidemeister type theorem for petal diagrams of knots}, Topology Appl. \textbf{267} (2019), 106896, \href{https://arxiv.org/abs/1812.08930}{arXiv:1812.08930}.
\bibitem{cm} C.~R.~Cornwell and N.~McNew, \emph{Unknotted cycles}, Electron. J. Combin. \textbf{29} (2022), no.~3, Paper~3.50, \href{https://arxiv.org/abs/2007.04917}{arXiv:2007.04917}.
\bibitem{epflw} A.~Elvey Price, W.~Fang, B.~Louf and M.~Wallner, \emph{Bivariate asymptotics via random walks: application to large genus maps}, \href{https://arxiv.org/abs/2506.06924v3}{arXiv:2506.06924v3} (2026).
\bibitem{epfw} A.~Elvey Price, W.~Fang and M.~Wallner, \emph{Compacted binary trees admit a stretched exponential}, J. Combin. Theory Ser. A \textbf{177} (2021), 105306, \href{https://arxiv.org/abs/1908.11181}{arXiv:1908.11181}.
\bibitem{epfw2} A.~Elvey Price, W.~Fang and M.~Wallner, \emph{Asymptotics of minimal deterministic finite automata recognizing a finite binary language}, 31st International Conference on Probabilistic, Combinatorial and Asymptotic Methods for the Analysis of Algorithms (AofA 2020), LIPIcs \textbf{159} (2020), 11:1--11:13.
\bibitem{epst} A.~Elvey Price, J.~Schabanel and P.~Th\'evenin, \emph{Stretched exponential asymptotics for bases of triangular bootstrap percolation}, \href{https://arxiv.org/abs/2607.18901}{arXiv:2607.18901} (2026).
\bibitem{survey} C.~Even-Zohar, \emph{Models of random knots}, J. Appl. Comput. Topol. \textbf{1} (2017), 263--296, \href{https://arxiv.org/abs/1711.10470}{arXiv:1711.10470}.
\bibitem{ehln} C.~Even-Zohar, J.~Hass, N.~Linial and T.~Nowik, \emph{Invariants of random knots and links}, Discrete Comput. Geom. \textbf{56} (2016), 274--314, \href{https://arxiv.org/abs/1411.3308}{arXiv:1411.3308}.
\bibitem{petal} C.~Even-Zohar, J.~Hass, N.~Linial and T.~Nowik, \emph{The distribution of knots in the Petaluma model}, Algebr. Geom. Topol. \textbf{18} (2018), 3647--3667, \href{https://arxiv.org/abs/1706.06571}{arXiv:1706.06571}.
\bibitem{pp2018} C.~Even-Zohar, \href{https://2018.permutationpatterns.com/docs/pp2018-program.pdf\#page=75}{\emph{Knots and permutations}}, Permutation Patterns 2018 conference program, pp.~75--81, joint work with J.~Hass, N.~Linial and T.~Nowik.
\bibitem{slides} C.~Even-Zohar, J.~Hass, N.~Linial and T.~Nowik, \href{https://2018.permutationpatterns.com/slides/Even-Zohar.pdf\#page=27}{\emph{Knots and permutations}}, Permutation Patterns 2018, slides~21, 27 and~\href{https://2018.permutationpatterns.com/slides/Even-Zohar.pdf\#page=34}{34}.
\bibitem{flajlou} P.~Flajolet and G.~Louchard, \emph{Analytic variations on the Airy distribution}, Algorithmica \textbf{31} (2001), 361--377.
\bibitem{fyz} M.~Fuchs, G.-R.~Yu and L.~Zhang, \emph{On the asymptotic growth of the number of tree-child networks}, European J. Combin. \textbf{93} (2021), 103278, \href{https://arxiv.org/abs/2003.08049}{arXiv:2003.08049}.
\bibitem{gdw} M.~Ghosh Dastidar and M.~Wallner, \emph{Asymptotics of relaxed $k$-ary trees}, 35th International Conference on Probabilistic, Combinatorial and Asymptotic Methods for the Analysis of Algorithms (AofA 2024), LIPIcs \textbf{302} (2024), 15:1--15:13, \href{https://arxiv.org/abs/2404.08415}{arXiv:2404.08415}.
\bibitem{isv} D.~Ioffe, S.~Shlosman and Y.~Velenik, \emph{An invariance principle to Ferrari--Spohn diffusions}, Comm. Math. Phys. \textbf{336} (2015), 905--932, \href{https://arxiv.org/abs/1403.5073}{arXiv:1403.5073}.
\bibitem{archive} M.~Kolli, \emph{The number of cancellable petal permutations: Lean~4 formalization and programs}, Zenodo, 2026, \href{https://doi.org/10.5281/zenodo.25658572}{doi:10.5281/zenodo.25658572}.
\bibitem{macstu} V.~J.~Maci\'a and B.~Stufler, \emph{Full asymptotic enumeration of tree-child networks via an Airy semigroup}, \href{https://arxiv.org/abs/2612.06641}{arXiv:2612.06641} (2026).
\bibitem{mz} P.~Maillard and O.~Zeitouni, \emph{Slowdown in branching Brownian motion with inhomogeneous variance}, Ann. Inst. Henri Poincar\'e Probab. Stat. \textbf{52} (2016), 1144--1160, \href{https://arxiv.org/abs/1307.3583}{arXiv:1307.3583}.
\bibitem{mallein} B.~Mallein, \emph{Maximal displacement of a branching random walk in time-inhomogeneous environment}, Stochastic Process. Appl. \textbf{125} (2015), 3958--4019, \href{https://arxiv.org/abs/1307.4496}{arXiv:1307.4496}.
\bibitem{mprtw} A.~McCurdy, J.~Parsley, E.~J.~Rawdon, B.~Tran and E.~Whalen, \emph{Knot types of Petaluma knots for 5, 7, 9, 11, and 13 petals}, dataset, University of St.~Thomas, 2021, \href{https://doi.org/10.62228/data.00006}{doi:10.62228/data.00006}.
\bibitem{pons} M.~Pons Viver, \emph{Counting tree-child and reticulation visible networks}, \href{https://arxiv.org/abs/2611.32460}{arXiv:2611.32460} (2026).
\bibitem{rs} M.~Reed and B.~Simon, \emph{Methods of modern mathematical physics IV: Analysis of operators}, Academic Press, 1978.
\bibitem{sunchen} Y.~Sun and C.~Chen, \emph{Obstructions to simplifying petal diagrams of knots}, manuscript, \href{https://github.com/sunyuchen625/hard-petal-diagrams-arxiv}{github.com/sunyuchen625/hard-petal-diagrams-arxiv}, accessed 26 December 2026.
\bibitem{titch} E.~C.~Titchmarsh, \emph{Eigenfunction expansions associated with second-order differential equations, Part~I}, 2nd ed., Clarendon Press, Oxford, 1962.
\bibitem{vern} A.~Vernitski, \emph{Some petal diagrams of the unknot are hard}, \href{https://arxiv.org/abs/2610.01596}{arXiv:2610.01596} (2026).
\end{thebibliography}
\endgroup
\end{document}